\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[sc]{mathpazo}
\usepackage{microtype}
\usepackage[letterpaper,textwidth=6.04in,textheight=8.83in,centering,headsep=17pt]{geometry}
\usepackage{xcolor}
\definecolor{link}{RGB}{18,68,104}
\usepackage[colorlinks=true,citecolor=link,linkcolor=link,urlcolor=link,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The Gaussian threshold for traces of Haar unitary matrices},pdfauthor={Anthony Andiles},pdfsubject={Random matrix theory and probability}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\op}{\mathrm{op}}
\newcommand{\tv}{d_{\mathrm{TV}}}
\newcommand{\Law}{\mathcal L}
\newcommand{\Gr}{\mathcal G}
\newcommand{\Dv}{\mathcal D}
\newcommand{\sg}{\operatorname{sgn}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\bW}{\mathcal W}
\newcommand{\dl}[1]{\frac{\dd #1}{2\pi\ii #1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\title[The Gaussian threshold for unitary traces]{The Gaussian threshold for traces\\ of Haar unitary matrices}
\author{Anthony Andiles}
\date{January 3, 2027}
\subjclass[2020]{Primary 60B20, 60F05. Secondary 15B52, 47B35}
\keywords{Haar unitary matrix, power traces, total variation, Toeplitz determinants}
\begin{abstract}
For a Haar unitary matrix of size $n$ we determine the total variation profile of the first $m$ normalized power traces against independent complex Gaussians. The transition is centered at $m_*=(n/\log n)(\log\log n-1+o(1))$ and has width $m_*/\log n$. We specify $m_*$ by a Laurent coefficient. At offset $t$ in units of this width, a single complex statistic captures the limiting likelihoods. Relative to a standard complex Gaussian the special unitary law corresponds to a shift by $e^{t/2}$, and the unitary law to a uniformly rotated shift. We give the optimal limiting error for estimating the determinant, an expansion in variation at the lower edge and logarithmic rates for shorter lists. The proof uses polynomial integration by parts, Toeplitz minors and a localized inversion of the joint transform.
\end{abstract}
\maketitle

\section{Introduction}

Let $U$ have Haar law on $\mathrm U(n)$ and let $V$ have Haar law on $\mathrm{SU}(n)$. Put
\[
 T_m(W)=\left(\frac{\tr W^j}{\sqrt j}\right)_{1\le j\le m},
 \qquad D=\det U .
\]
Write $\gamma_m$ for the law of $m$ independent complex Gaussians of density $\pi^{-1}e^{-|z|^2}$ and $\nu$ for uniform probability on the unit circle $\T$. All logarithms are natural. We use $\tv(\mu,\mu')=\sup_A|\mu(A)-\mu'(A)|$.

\begin{theorem}[The threshold]\label{th:main}
For $m=m(n)\ge1$ put $t_n=m\log n/n-\log\log n$ and
\begin{align*}
 d_U&=\tv(\Law(T_m(U)),\gamma_m),&
 d_S&=\tv(\Law(T_m(V)),\gamma_m),\\
 d_D&=\tv(\Law(T_m(U)),\Law(T_m(V))),&
 d_J&=\tv(\Law(T_m(U),D),\gamma_m\otimes\nu).
\end{align*}
If $\limsup t_n<-1$, all four distances tend to zero. If $\liminf t_n>-1$, all four tend to one, and explicit functions $f_n$ of the observed traces satisfy
$\E|f_n(T_m(U))-D|^2\to0$.
\end{theorem}

Diaconis and Shahshahani \cite{DS} proved a Gaussian limit for a fixed number of traces. Every joint moment of fixed order eventually equals its Gaussian value uniformly over indices up to $m=o(n)$. Theorem~\ref{th:main} shows that a single event can nevertheless separate the laws in this range.

Johansson \cite{J} proved rapid Gaussian approximation for fixed trigonometric linear statistics. Courteaut, Johansson and Lambert \cite{CJL} gave total variation bounds for a single normalized trace of a power that can grow with $n$. For $m=\lfloor n^a\rfloor$, $0<a<1/2$, Johansson and Lambert \cite{JL} obtained superexponential total variation bounds. They proved Wasserstein convergence for $m=o(n^{2/3})$ and identified the threshold for failure as an open question \cite[\S1.1 of the arXiv version]{JL}.

Theorem~\ref{th:profile} below locates the transition on the finer scale $n\log\log n/(\log n)^2$ and gives the limiting distances throughout it. To see why the determinant is relevant, let $R_\phi x=(e^{\ii j\phi/n}x_j)_{j\le m}$. One may realize $U=e^{\ii\phi/n}V$ with $\phi$ uniform on $[0,2\pi)$ and independent of $V$. Rotating the data back by $R_{-\phi}$ gives the exact identities
\begin{equation}\label{eq:tv}
 d_J=d_S,\qquad
 d_D=\tv\big(\Law(T_m(U),D),\Law(T_m(U))\otimes\nu\big).
\end{equation}
Indeed both $\gamma_m$ and the law of $T_m(U)$ are invariant under $R_\phi$. Thus $d_U\le d_J$ and $d_D\le 2d_J$.

\subsection{The observable and a rate}
Let
\begin{equation}\label{eq:b}
 h(z)=\sum_{j=1}^m\frac{z^j}{j},\quad H=h(1),\quad
 b(z)=\exp(h(z)+h(z^{-1})),\quad B=[z^n]b(z).
\end{equation}
Brackets denote Laurent coefficients. For $x\in\C^m$ define
\begin{equation}\label{eq:X}
 X(x)=(-1)^n e^H [z^n]\exp\left(
   \sum_{j=1}^m\frac{\overline{x_j}z^{-j}-x_jz^j}{\sqrt j}\right).
\end{equation}
The phase in this formula is suggested by
$P(z)=(-z)^n D\,\overline{P(z)}$ on $\T$, where $P(z)=\det(I-zU)$.
Replace the logarithm of $P$ by its Taylor polynomial of degree $m$ before forming the quotient. In particular $X(R_\phi x)=e^{\ii\phi}X(x)$.
For $G\sim\gamma_m$, denote the exponential in \eqref{eq:X} by $A_G(z)$. The Gaussian characteristic function gives $\E A_G(z)\overline{A_G(w)}=e^{-2H}b(z/w)$ for $z,w\in\T$. Consequently
\begin{equation}\label{eq:Gaussian}
 \E|X(G)|^2=B .
\end{equation}

We use $r=n/m$. Several estimates concern the range
\begin{equation}\label{eq:scale}
 m\sim n\log\log n/\log n,\qquad
 r\log r\sim\log m,\qquad r\longrightarrow\infty .
\end{equation}
The first relation implies the other two. Estimates of the form $\exp(o(r))$ may depend on the sequence in \eqref{eq:scale}.

\subsection{The profile for the entire observation}
Write $B=B(n,m)$ and define the center and width by
\[
 m_*(n)=\min\{m\ge1:B(n,m)\ge1\},\qquad w_n=m_*(n)/\log n .
\]
The minimum exists since $[z^n]e^{h(z)}=1$ for $m\ge n$.
For $Z\sim\gamma_1$ and $0\le\lambda<\infty$ define
\[
 l_\lambda(z)=e^{2\sqrt\lambda\,\Re z-\lambda},\qquad
 \bar l_\lambda(z)=e^{-\lambda}I_0(2\sqrt\lambda\,|z|),
 \qquad I_0(v)=\int_{0}^{2\pi}e^{v\cos t}\,\frac{\dd t}{2\pi}.
\]
Use $\Phi_{\rm N}$ for the standard real normal distribution function.

\begin{theorem}[Exact profile]\label{th:profile}
If $B(n,m)\to\lambda\in[0,\infty]$, then
\begin{align}
 d_S=d_J&\ \longrightarrow\
 F_S(\lambda)=2\Phi_{\rm N}(\sqrt{\lambda/2})-1,\notag\\
 d_U&\ \longrightarrow\
 F_U(\lambda)=\tfrac12\E|\bar l_\lambda(Z)-1|,\label{eq:profile}\\
 d_D&\ \longrightarrow\
 F_D(\lambda)=\tfrac12\E|l_\lambda(Z)-\bar l_\lambda(Z)|.\notag
\end{align}
All three functions have value one at infinity. In particular, for
$m=m_*+\lfloor t w_n\rfloor$ the limits are given by $\lambda=e^t$, with convergence uniform for $t$ in compact intervals. More generally $(m-m_*)/w_n\to\pm\infty$ gives the corresponding endpoint.
\end{theorem}

\begin{figure}[tb]
\centering
\begingroup\setlength{\unitlength}{1bp}\footnotesize
\begin{picture}(370,156)
\put(0,0){\pdfliteral{q 0.84 G 0.35 w 30 24.00 m 356 24.00 l S Q}}
\put(25.00,24.00){\makebox(0,0)[r]{$0$}}
\put(0,0){\pdfliteral{q 0.84 G 0.35 w 30 51.00 m 356 51.00 l S Q}}
\put(25.00,51.00){\makebox(0,0)[r]{$0.25$}}
\put(0,0){\pdfliteral{q 0.84 G 0.35 w 30 78.00 m 356 78.00 l S Q}}
\put(25.00,78.00){\makebox(0,0)[r]{$0.5$}}
\put(0,0){\pdfliteral{q 0.84 G 0.35 w 30 105.00 m 356 105.00 l S Q}}
\put(25.00,105.00){\makebox(0,0)[r]{$0.75$}}
\put(0,0){\pdfliteral{q 0.84 G 0.35 w 30 132.00 m 356 132.00 l S Q}}
\put(25.00,132.00){\makebox(0,0)[r]{$1$}}
\put(0,0){\pdfliteral{q 0.28 G 0.50 w 30.00 21 m 30.00 24 l S Q}}
\put(30.00,13.00){\makebox(0,0)[]{$-6$}}
\put(0,0){\pdfliteral{q 0.28 G 0.50 w 95.20 21 m 95.20 24 l S Q}}
\put(95.20,13.00){\makebox(0,0)[]{$-4$}}
\put(0,0){\pdfliteral{q 0.28 G 0.50 w 160.40 21 m 160.40 24 l S Q}}
\put(160.40,13.00){\makebox(0,0)[]{$-2$}}
\put(0,0){\pdfliteral{q 0.28 G 0.50 w 225.60 21 m 225.60 24 l S Q}}
\put(225.60,13.00){\makebox(0,0)[]{$0$}}
\put(0,0){\pdfliteral{q 0.28 G 0.50 w 290.80 21 m 290.80 24 l S Q}}
\put(290.80,13.00){\makebox(0,0)[]{$2$}}
\put(0,0){\pdfliteral{q 0.28 G 0.50 w 356.00 21 m 356.00 24 l S Q}}
\put(356.00,13.00){\makebox(0,0)[]{$4$}}
\put(0,0){\pdfliteral{q 0.54 G [1.2 2.8] 0 d 0.6 w 225.60 24 m 225.60 132 l S Q}}
\put(0,0){\pdfliteral{q 0.28 G 0.5 w 30 132 m 30 24 l 356 24 l S Q}}
\put(0,0){\pdfliteral{q 1 J 1 j 0.03 0.25 0.46 RG 1.45 w 30.000 27.033 m 31.630 27.110 l 33.260 27.188 l 34.890 27.269 l 36.520 27.352 l 38.150 27.437 l 39.780 27.524 l 41.410 27.613 l 43.040 27.704 l 44.670 27.798 l 46.300 27.894 l 47.930 27.992 l 49.560 28.093 l 51.190 28.197 l 52.820 28.303 l 54.450 28.412 l 56.080 28.524 l 57.710 28.638 l 59.340 28.755 l 60.970 28.876 l 62.600 28.999 l 64.230 29.125 l 65.860 29.255 l 67.490 29.388 l 69.120 29.524 l 70.750 29.664 l 72.380 29.807 l 74.010 29.953 l 75.640 30.104 l 77.270 30.258 l 78.900 30.416 l 80.530 30.578 l 82.160 30.745 l 83.790 30.915 l 85.420 31.090 l 87.050 31.269 l 88.680 31.452 l 90.310 31.640 l 91.940 31.833 l 93.570 32.031 l 95.200 32.234 l 96.830 32.442 l 98.460 32.655 l 100.090 32.873 l 101.720 33.097 l 103.350 33.326 l 104.980 33.561 l 106.610 33.802 l 108.240 34.049 l 109.870 34.302 l 111.500 34.562 l 113.130 34.828 l 114.760 35.100 l 116.390 35.380 l 118.020 35.666 l 119.650 35.960 l 121.280 36.260 l 122.910 36.569 l 124.540 36.884 l 126.170 37.208 l 127.800 37.540 l 129.430 37.879 l 131.060 38.228 l 132.690 38.584 l 134.320 38.950 l 135.950 39.324 l 137.580 39.708 l 139.210 40.101 l 140.840 40.504 l 142.470 40.916 l 144.100 41.339 l 145.730 41.771 l 147.360 42.215 l 148.990 42.669 l 150.620 43.133 l 152.250 43.609 l 153.880 44.097 l 155.510 44.596 l 157.140 45.107 l 158.770 45.630 l 160.400 46.166 l 162.030 46.714 l 163.660 47.275 l 165.290 47.849 l 166.920 48.436 l 168.550 49.037 l 170.180 49.652 l 171.810 50.281 l 173.440 50.925 l 175.070 51.583 l 176.700 52.256 l 178.330 52.944 l 179.960 53.648 l 181.590 54.367 l 183.220 55.102 l 184.850 55.853 l 186.480 56.620 l 188.110 57.403 l 189.740 58.204 l 191.370 59.021 l 193.000 59.855 l 194.630 60.706 l 196.260 61.575 l 197.890 62.461 l 199.520 63.365 l 201.150 64.287 l 202.780 65.226 l 204.410 66.183 l 206.040 67.158 l 207.670 68.150 l 209.300 69.161 l 210.930 70.189 l 212.560 71.235 l 214.190 72.299 l 215.820 73.380 l 217.450 74.478 l 219.080 75.592 l 220.710 76.724 l 222.340 77.872 l 223.970 79.035 l 225.600 80.214 l 227.230 81.408 l 228.860 82.616 l 230.490 83.837 l 232.120 85.071 l 233.750 86.318 l 235.380 87.575 l 237.010 88.843 l 238.640 90.120 l 240.270 91.406 l 241.900 92.698 l 243.530 93.996 l 245.160 95.298 l 246.790 96.603 l 248.420 97.910 l 250.050 99.216 l 251.680 100.520 l 253.310 101.821 l 254.940 103.116 l 256.570 104.404 l 258.200 105.682 l 259.830 106.949 l 261.460 108.202 l 263.090 109.440 l 264.720 110.660 l 266.350 111.860 l 267.980 113.037 l 269.610 114.191 l 271.240 115.318 l 272.870 116.416 l 274.500 117.484 l 276.130 118.519 l 277.760 119.520 l 279.390 120.484 l 281.020 121.411 l 282.650 122.298 l 284.280 123.144 l 285.910 123.949 l 287.540 124.711 l 289.170 125.429 l 290.800 126.104 l 292.430 126.735 l 294.060 127.322 l 295.690 127.865 l 297.320 128.366 l 298.950 128.824 l 300.580 129.242 l 302.210 129.620 l 303.840 129.960 l 305.470 130.263 l 307.100 130.533 l 308.730 130.770 l 310.360 130.977 l 311.990 131.157 l 313.620 131.311 l 315.250 131.442 l 316.880 131.553 l 318.510 131.646 l 320.140 131.722 l 321.770 131.784 l 323.400 131.835 l 325.030 131.875 l 326.660 131.907 l 328.290 131.931 l 329.920 131.950 l 331.550 131.964 l 333.180 131.975 l 334.810 131.983 l 336.440 131.988 l 338.070 131.992 l 339.700 131.995 l 341.330 131.997 l 342.960 131.998 l 344.590 131.999 l 346.220 131.999 l 347.850 132.000 l 349.480 132.000 l 351.110 132.000 l 352.740 132.000 l 354.370 132.000 l 356.000 132.000 l S Q}}
\put(0,0){\pdfliteral{q 1 J 0.03 0.25 0.46 RG 1.45 w 61 146 m 81 146 l S Q}}
\put(86.00,146.00){\makebox(0,0)[l]{$F_S=F_J$}}
\put(0,0){\pdfliteral{q 1 J 1 j 0.68 0.23 0.06 RG 1.45 w [5 2.5] 0 d 30.000 24.098 m 31.630 24.103 l 33.260 24.109 l 34.890 24.114 l 36.520 24.120 l 38.150 24.126 l 39.780 24.133 l 41.410 24.140 l 43.040 24.147 l 44.670 24.154 l 46.300 24.162 l 47.930 24.171 l 49.560 24.179 l 51.190 24.188 l 52.820 24.198 l 54.450 24.208 l 56.080 24.219 l 57.710 24.230 l 59.340 24.242 l 60.970 24.254 l 62.600 24.267 l 64.230 24.281 l 65.860 24.295 l 67.490 24.310 l 69.120 24.326 l 70.750 24.343 l 72.380 24.361 l 74.010 24.379 l 75.640 24.398 l 77.270 24.419 l 78.900 24.440 l 80.530 24.463 l 82.160 24.486 l 83.790 24.511 l 85.420 24.537 l 87.050 24.565 l 88.680 24.594 l 90.310 24.624 l 91.940 24.656 l 93.570 24.689 l 95.200 24.724 l 96.830 24.761 l 98.460 24.800 l 100.090 24.841 l 101.720 24.884 l 103.350 24.929 l 104.980 24.976 l 106.610 25.026 l 108.240 25.078 l 109.870 25.133 l 111.500 25.191 l 113.130 25.251 l 114.760 25.315 l 116.390 25.382 l 118.020 25.452 l 119.650 25.526 l 121.280 25.603 l 122.910 25.685 l 124.540 25.770 l 126.170 25.860 l 127.800 25.954 l 129.430 26.053 l 131.060 26.156 l 132.690 26.265 l 134.320 26.380 l 135.950 26.500 l 137.580 26.626 l 139.210 26.758 l 140.840 26.897 l 142.470 27.043 l 144.100 27.196 l 145.730 27.356 l 147.360 27.524 l 148.990 27.701 l 150.620 27.886 l 152.250 28.080 l 153.880 28.283 l 155.510 28.497 l 157.140 28.721 l 158.770 28.955 l 160.400 29.201 l 162.030 29.458 l 163.660 29.728 l 165.290 30.010 l 166.920 30.306 l 168.550 30.616 l 170.180 30.940 l 171.810 31.280 l 173.440 31.635 l 175.070 32.007 l 176.700 32.395 l 178.330 32.802 l 179.960 33.227 l 181.590 33.671 l 183.220 34.135 l 184.850 34.620 l 186.480 35.126 l 188.110 35.654 l 189.740 36.205 l 191.370 36.780 l 193.000 37.380 l 194.630 38.005 l 196.260 38.656 l 197.890 39.334 l 199.520 40.040 l 201.150 40.775 l 202.780 41.539 l 204.410 42.333 l 206.040 43.158 l 207.670 44.015 l 209.300 44.905 l 210.930 45.827 l 212.560 46.783 l 214.190 47.774 l 215.820 48.799 l 217.450 49.860 l 219.080 50.957 l 220.710 52.090 l 222.340 53.260 l 223.970 54.466 l 225.600 55.710 l 227.230 56.990 l 228.860 58.307 l 230.490 59.662 l 232.120 61.052 l 233.750 62.479 l 235.380 63.941 l 237.010 65.438 l 238.640 66.969 l 240.270 68.533 l 241.900 70.129 l 243.530 71.755 l 245.160 73.411 l 246.790 75.094 l 248.420 76.802 l 250.050 78.534 l 251.680 80.288 l 253.310 82.060 l 254.940 83.849 l 256.570 85.651 l 258.200 87.464 l 259.830 89.284 l 261.460 91.108 l 263.090 92.933 l 264.720 94.755 l 266.350 96.570 l 267.980 98.374 l 269.610 100.164 l 271.240 101.934 l 272.870 103.682 l 274.500 105.401 l 276.130 107.090 l 277.760 108.742 l 279.390 110.354 l 281.020 111.923 l 282.650 113.443 l 284.280 114.911 l 285.910 116.325 l 287.540 117.680 l 289.170 118.974 l 290.800 120.204 l 292.430 121.368 l 294.060 122.464 l 295.690 123.492 l 297.320 124.451 l 298.950 125.339 l 300.580 126.159 l 302.210 126.910 l 303.840 127.593 l 305.470 128.212 l 307.100 128.767 l 308.730 129.262 l 310.360 129.700 l 311.990 130.084 l 313.620 130.418 l 315.250 130.707 l 316.880 130.953 l 318.510 131.160 l 320.140 131.334 l 321.770 131.478 l 323.400 131.596 l 325.030 131.691 l 326.660 131.767 l 328.290 131.826 l 329.920 131.873 l 331.550 131.908 l 333.180 131.935 l 334.810 131.954 l 336.440 131.969 l 338.070 131.979 l 339.700 131.986 l 341.330 131.991 l 342.960 131.994 l 344.590 131.996 l 346.220 131.998 l 347.850 131.999 l 349.480 131.999 l 351.110 132.000 l 352.740 132.000 l 354.370 132.000 l 356.000 132.000 l S Q}}
\put(0,0){\pdfliteral{q 1 J 0.68 0.23 0.06 RG 1.45 w [5 2.5] 0 d 175 146 m 195 146 l S Q}}
\put(200.00,146.00){\makebox(0,0)[l]{$F_U$}}
\put(0,0){\pdfliteral{q 1 J 1 j 0.02 0.42 0.36 RG 1.55 w [1 2.7] 0 d 30.000 27.033 m 31.630 27.109 l 33.260 27.188 l 34.890 27.269 l 36.520 27.351 l 38.150 27.436 l 39.780 27.523 l 41.410 27.612 l 43.040 27.703 l 44.670 27.797 l 46.300 27.893 l 47.930 27.991 l 49.560 28.092 l 51.190 28.196 l 52.820 28.302 l 54.450 28.411 l 56.080 28.522 l 57.710 28.636 l 59.340 28.753 l 60.970 28.874 l 62.600 28.997 l 64.230 29.123 l 65.860 29.252 l 67.490 29.385 l 69.120 29.521 l 70.750 29.660 l 72.380 29.803 l 74.010 29.950 l 75.640 30.100 l 77.270 30.254 l 78.900 30.412 l 80.530 30.574 l 82.160 30.739 l 83.790 30.909 l 85.420 31.084 l 87.050 31.262 l 88.680 31.445 l 90.310 31.633 l 91.940 31.825 l 93.570 32.022 l 95.200 32.224 l 96.830 32.431 l 98.460 32.644 l 100.090 32.861 l 101.720 33.084 l 103.350 33.312 l 104.980 33.546 l 106.610 33.786 l 108.240 34.032 l 109.870 34.284 l 111.500 34.542 l 113.130 34.806 l 114.760 35.077 l 116.390 35.355 l 118.020 35.639 l 119.650 35.931 l 121.280 36.229 l 122.910 36.535 l 124.540 36.848 l 126.170 37.169 l 127.800 37.497 l 129.430 37.834 l 131.060 38.178 l 132.690 38.531 l 134.320 38.893 l 135.950 39.263 l 137.580 39.642 l 139.210 40.029 l 140.840 40.426 l 142.470 40.833 l 144.100 41.249 l 145.730 41.675 l 147.360 42.110 l 148.990 42.556 l 150.620 43.012 l 152.250 43.479 l 153.880 43.956 l 155.510 44.444 l 157.140 44.943 l 158.770 45.453 l 160.400 45.975 l 162.030 46.508 l 163.660 47.053 l 165.290 47.610 l 166.920 48.179 l 168.550 48.761 l 170.180 49.354 l 171.810 49.960 l 173.440 50.579 l 175.070 51.210 l 176.700 51.854 l 178.330 52.512 l 179.960 53.182 l 181.590 53.865 l 183.220 54.561 l 184.850 55.271 l 186.480 55.994 l 188.110 56.729 l 189.740 57.478 l 191.370 58.241 l 193.000 59.016 l 194.630 59.804 l 196.260 60.604 l 197.890 61.418 l 199.520 62.243 l 201.150 63.081 l 202.780 63.931 l 204.410 64.793 l 206.040 65.665 l 207.670 66.549 l 209.300 67.443 l 210.930 68.347 l 212.560 69.260 l 214.190 70.183 l 215.820 71.113 l 217.450 72.052 l 219.080 72.997 l 220.710 73.949 l 222.340 74.906 l 223.970 75.868 l 225.600 76.833 l 227.230 77.802 l 228.860 78.773 l 230.490 79.744 l 232.120 80.716 l 233.750 81.686 l 235.380 82.655 l 237.010 83.621 l 238.640 84.582 l 240.270 85.538 l 241.900 86.488 l 243.530 87.431 l 245.160 88.365 l 246.790 89.290 l 248.420 90.205 l 250.050 91.108 l 251.680 92.000 l 253.310 92.878 l 254.940 93.743 l 256.570 94.594 l 258.200 95.429 l 259.830 96.249 l 261.460 97.054 l 263.090 97.842 l 264.720 98.614 l 266.350 99.369 l 267.980 100.107 l 269.610 100.828 l 271.240 101.533 l 272.870 102.220 l 274.500 102.892 l 276.130 103.547 l 277.760 104.186 l 279.390 104.809 l 281.020 105.418 l 282.650 106.011 l 284.280 106.590 l 285.910 107.154 l 287.540 107.705 l 289.170 108.243 l 290.800 108.768 l 292.430 109.280 l 294.060 109.781 l 295.690 110.269 l 297.320 110.747 l 298.950 111.213 l 300.580 111.668 l 302.210 112.114 l 303.840 112.549 l 305.470 112.974 l 307.100 113.390 l 308.730 113.796 l 310.360 114.194 l 311.990 114.582 l 313.620 114.962 l 315.250 115.334 l 316.880 115.698 l 318.510 116.053 l 320.140 116.401 l 321.770 116.741 l 323.400 117.074 l 325.030 117.400 l 326.660 117.718 l 328.290 118.030 l 329.920 118.335 l 331.550 118.633 l 333.180 118.925 l 334.810 119.211 l 336.440 119.490 l 338.070 119.763 l 339.700 120.031 l 341.330 120.292 l 342.960 120.548 l 344.590 120.799 l 346.220 121.044 l 347.850 121.284 l 349.480 121.519 l 351.110 121.749 l 352.740 121.973 l 354.370 122.193 l 356.000 122.408 l S Q}}
\put(0,0){\pdfliteral{q 1 J 0.02 0.42 0.36 RG 1.55 w [1 2.7] 0 d 273 146 m 293 146 l S Q}}
\put(298.00,146.00){\makebox(0,0)[l]{$F_D$}}
\put(365.00,13.00){\makebox(0,0)[]{$t$}}
\end{picture}
\endgroup

\caption{Limiting total variation at $m_*+\lfloor t w_n\rfloor$. The curves show $F_S(e^t)$ for the special unitary law against the Gaussian, $F_U(e^t)$ for the unitary law against the Gaussian, and $F_D(e^t)$ between the matrix laws. The dotted vertical line is $B\to1$.}\label{fig:profiles}
\end{figure}

At the center the limits for $d_S,d_U,d_D$ are approximately $0.5205$, $0.2936$ and $0.4892$, respectively (Figure~\ref{fig:profiles}). The width is asymptotic to $n\log\log n/(\log n)^2$. The centering by a coefficient is significant. Keeping any fixed number of terms of the logarithmic expansion below does not in itself locate the center to within this width.

For $\phi\in\mathbb R$ let $\mu_\phi=\Law(R_\phi T_m(V))$ and put
$\mathcal L_\phi=\dd\mu_\phi/\dd\gamma_m$ when it exists. Let $\|\cdot\|_1$ be the $L^1(\gamma_m)$ norm. We will obtain the following approximation, which controls all tests at once.

\begin{theorem}[Likelihood and lower edge]\label{th:lik}
In \eqref{eq:scale} the laws $\mu_\phi$ have densities for all large $n$. If $B=O(1)$, then
\begin{equation}\label{eq:clipL}
 \lim_{H_0\to\infty}\limsup_{n\to\infty}\sup_\phi
 \left\|\mathcal L_\phi-
 \min\{H_0,\exp(2\Re(e^{-\ii\phi}X)-B)\}\right\|_1=0 .
\end{equation}
If $B\to0$ in \eqref{eq:scale}, for every fixed integer $h_0\ge0$,
\begin{equation}\label{eq:edgeexp}
 \sup_\phi\left\|\mathcal L_\phi-
 e^{-B}\sum_{j=0}^{h_0}\frac{(2\Re(e^{-\ii\phi}X))^j}{j!}\right\|_1
 =O_{h_0}(B^{(h_0+1)/2}).
\end{equation}
Consequently, on this lower edge,
\[
 d_D\sim d_S=d_J\sim\sqrt{B/\pi},\qquad d_U\sim B/e .
\]
\end{theorem}

Averaging over the determinant angle cancels the linear term. This is why the ordinary unitary distance has a different order at the lower edge. The truncation in \eqref{eq:clipL} avoids a tail assumption on the exponential of the statistic. Theorems~\ref{th:profile} and \ref{th:lik} are proved in Sections~\ref{sec:center}--\ref{sec:conclusion}.

\subsection{Moment comparison and shorter lists}
\begin{theorem}[Quantitative comparison]\label{th:quant}
In \eqref{eq:scale},
\begin{align}
 \log B&=\log m-r(\log r+\log\log r-1)+o(r),\label{eq:br}\\
 d_J&\le\sqrt B\,\exp(o(r)).\label{eq:rate}
\end{align}
If $Z\sim\gamma_1$ and $Y=\overline D X(T_m(U))/\sqrt B$, then for each fixed pair of nonnegative integers $p,q$,
\begin{equation}\label{eq:moments}
 \E Y^p\overline Y^{\,q}
  =\E(Z+\sqrt B)^p(\overline Z+\sqrt B)^q
       +O(m^{-1/3+o(1)}).
\end{equation}
By rotation, the variable $Y$ is independent of $D$ and has the law of $X(T_m(V))/\sqrt B$. For $X(G)/\sqrt B$ the analogous formula holds with mean zero.
\end{theorem}

\begin{corollary}\label{cor:rate}
If $t_n\to a<-1$ with $a$ finite, then
\[
 \lim_{n\to\infty}\frac{\log d_D}{r}
 =\lim_{n\to\infty}\frac{\log d_J}{r}=\frac{a+1}{2}.
\]
If $B\to\lambda\in(0,\infty)$ in \eqref{eq:scale}, the statistic $X/\sqrt B$ converges in law under the Gaussian, special unitary and unitary models, respectively, to
\[
 Z,\qquad Z+\sqrt\lambda,\qquad D_0(Z+\sqrt\lambda),
\]
where $D_0\sim\nu$ is independent of $Z$.
\end{corollary}

\begin{proof}[Proof of Theorem \ref{th:main} and Corollary \ref{cor:rate} from Theorem \ref{th:quant}]
If $t_n\to a$ is finite, then $\log r+\log\log r=\log\log n+o(1)$ and
\begin{equation}\label{eq:location}
 \log B=(a+1+o(1))r .
\end{equation}
The upper bounds follow from \eqref{eq:tv} and \eqref{eq:rate}.
For $a>-1$, the first two moments in \eqref{eq:moments} give
\[
 \E\left|X(T_m(U))/B-D\right|^2=(1+o(1))/B.
\]
For $V$ the target is $1$, with the same error. By \eqref{eq:Gaussian} the Gaussian statistic $X(G)/B$ tends to zero in mean square. Testing the modulus against $1/2$ separates both matrix laws from the Gaussian. Testing membership in a disk of radius $B^{-1/4}$ about $1$ separates the two matrix laws, since $D$ is uniform. Projection onto fewer coordinates can only decrease each distance. Comparing with a prefix having fixed limiting $a$ on the appropriate side of $-1$ proves the full theorem and specifies $f_n$ by discarding any extra traces.

For the rate when $a<-1$, take the two joint laws in the second identity of \eqref{eq:tv}. The means of $\overline D X/\sqrt B$ differ by $(1+o(1))\sqrt B$, since $B=m^{o(1)}$ by \eqref{eq:br}. Its absolute moments of every fixed even order $2k$ are bounded under both laws. H\"older's inequality against their absolute difference gives $\sqrt B\ll_k d_D^{1-1/(2k)}$. Take logarithms, divide by $r$ and let $k$ grow after the limit in $n$. The remaining claims follow by the method of moments, Gaussian moment determinacy and the rotation identity for $X$.
\end{proof}

\begin{theorem}[Rate for all shorter lists]\label{th:allrates}
If $\limsup t_n<-1$ and $m\ge1$, put
\[
 F=r(\log r+\log\log r-1)-\log m,\qquad r=n/m.
\]
Then $F\to\infty$ and
\[
 \log d_D\sim\log d_S=\log d_J\sim-F/2 .
\]
In particular, if $m=\lfloor n^\alpha\rfloor$ for fixed $0\le\alpha<1$, then
$\log d_D\sim-\tfrac12(1-\alpha)n^{1-\alpha}\log n$.
\end{theorem}

This last statement includes the case of a single trace. The determinant constraint changes its law by an amount on the logarithmic scale of $1/\sqrt{n!}$. Section~\ref{sec:rates} proves the rate for all these lists.

\subsection{Structure of the proof}
The first part of the proof gives the two sides of the threshold and controls all shorter lists. The upper bound must hold for all events. We construct polynomial vector fields on the eigenangle torus that implement Gaussian integration by parts for all observed coordinates at once. An error can escape the polynomial system only by reaching degree close to $n$. The norm of the inverse depends on how the degree is divided between positive and negative powers. Keeping track of this division removes a factor of two in a squared norm at each of order $r$ steps. The resulting integral of a logarithmic weight gives the constant $-1$ in Theorem~\ref{th:main}.

The lower bound uses a different description of the same scale. A saddle point gives the size of $B$. The winding number formula of B\"ottcher and Widom turns the moments of $Y$ into integrals in which the main terms come from pairings. In particular the comparison on the Gaussian side and the statistic on the other side have matching exponential rates.

The second part extracts the likelihood. Section~\ref{sec:phasereg} corrects an approximate integration by parts field so that it fixes every observed trace. Sections~\ref{sec:gas} and \ref{sec:transport} invert a restricted Fourier transform by a sum over signed points and a complex change of contour. Sections~\ref{sec:realinv}--\ref{sec:jac} remove the restriction by translating many coordinates simultaneously. In Section~\ref{sec:conclusion} we use two independent Gaussian extensions of the data to preserve the expansion through projection.

For background on the exact moment range see \cite[Theorem 2.1]{DE}. Gaussian comparison for a growing set of traces also enters the model of Sawin \cite[\S3]{Sawin}. A related question about random deletion of traces appears in \cite{MO}. Our results concern the full consecutive list. The question for a randomly thinned list is separate.

\section{A Gaussian norm for trace polynomials}\label{sec:wick}

For $j\ne0$ use formal variables $P_j$ with $P_{-j}=\overline{P_j}$ on evaluation. There are two evaluations. Under the Gaussian law $P_j=\sqrt j\,G_j$ for $j>0$, with independent standard complex $G_j$. Under Haar measure $P_j=\tr U^j$. Denote the two $L^2$ norms by $\|\cdot\|_G$ and $\|\cdot\|_U$. Write $\partial_j$ for formal differentiation in $P_j$, treating opposite variables as independent. Let $\bW$ be Wick ordering, defined coefficientwise by
\[
 \bW\exp\left(\sum_{j\ne0}t_jP_j\right)
 =\exp\left(\sum_{j\ne0}t_jP_j-\sum_{j>0}jt_jt_{-j}\right).
\]
We only need finitely many variables at any stage.
For a finitely supported multiplicity vector $\alpha$, set
\[
 z_\alpha=\prod_{j\ne0}|j|^{\alpha_j}\alpha_j!,
 \qquad e_\alpha=z_\alpha^{-1/2}\bW(P^\alpha).
\]
The Gaussian exponential formula gives an orthonormal basis of the polynomial space. Put
\[
 C_h=P_h-|h|\partial_{-h},\qquad A_h=|h|\partial_h\qquad(h\ne0).
\]
They are adjoints in the Gaussian norm. On $e_\alpha$, $C_h$ adds one $h$ with coefficient $\sqrt{|h|(\alpha_h+1)}$ and $A_h$ removes one with coefficient $\sqrt{|h|\alpha_h}$. These rules follow by differentiating the generating function.

The two degrees of a monomial are $\sum_{j>0}j\alpha_j$ and $\sum_{j<0}|j|\alpha_j$. Wick ordering lowers both by the same amount in every lower term. We will use the following comparison even when the sum of the two degrees exceeds $n$.

\begin{lemma}[Separate degree bounds]\label{lem:transfer}
If both degrees of every monomial in $F$ are at most $(1-\epsilon)n$, with $0<\epsilon<1$, then
\begin{equation}\label{eq:transfer}
 \|F\|_U\le 2^{1/\epsilon}\|F\|_G.
\end{equation}
For a polynomial in the positive variables alone, $\|F\|_U\le\|F\|_G$ without any degree restriction.
\end{lemma}

\begin{proof}
Let $s_\lambda$ be the Schur function in power sum coordinates, and let $\lambda'$ denote the transposed partition. By the Hall scalar product \cite[Ch.~I, \S4]{Mac}, the polynomials
\[
 F_{\lambda,\mu}=\bW\big(s_\lambda(P_+)s_\mu(P_-)\big)
\]
are orthonormal for the Gaussian law. Here $P_+$ and $P_-$ use respectively $P_j$ and $P_{-j}$ as the $j$th power sum for $j>0$. This follows also by applying the two copies of the Hall pairing to the orthonormal monomials above. The degree bounds select the basis with $|\lambda|,|\mu|\le(1-\epsilon)n$. In the positive variables alone, specialization kills partitions of length $>n$ and gives orthonormal characters on the others, by the alternant formula and Weyl integration.

For the mixed case we give the specialization argument. Let $z_1,\dots,z_n$ be the eigenvalues, and use alphabets $x,y$ of sizes $u,v$ large enough for the partitions under consideration. Apply the dual Cauchy identity in formal power sums, then Wick order coefficientwise before specializing to the eigenvalues. This gives
\begin{equation}\label{eq:dual}
 \sum_{\lambda,\mu}F_{\lambda,\mu}(U)s_{\lambda'}(x)s_{\mu'}(y)
 =\prod_{a,i}(1+z_a x_i)
  \prod_{a,j}(1+z_a^{-1}y_j)
  \prod_{i,j}(1-x_i y_j).
\end{equation}
Indeed the Wick correction is $\exp(-\sum_{k\ge1}p_k(x)p_k(y)/k)$, where $p_k$ denotes a power sum. Multiply \eqref{eq:dual} by the three Vandermonde determinants in $x,y,z$. Up to an overall sign the right side becomes
\[
 \prod_i x_i^{n+u+v-1}\prod_a z_a^{-v}
 \,\Delta(-x_1^{-1},\ldots,-x_u^{-1},z_1,\ldots,z_n,-y_1,\ldots,-y_v).
\]
Extract the monomial with exponents $\lambda'_i+u-i$ in $x_i$ and $\mu'_j+v-j$ in $y_j$. Subtracting $v$ from the exponents in the large determinant, the positions used by $x$ and $y$ are respectively
\begin{equation}\label{eq:holes}
 n-1+i-\lambda'_i,\qquad \mu'_j-j .
\end{equation}
A repetition gives zero. Otherwise the complement in $[-v,n+u-1]\cap\Z$ gives the exponents of a single alternant in $z$. After division by $\Delta(z)$, the resulting ratios for distinct exponent sets are orthonormal under Haar measure. This follows by canceling $|\Delta(z)|^2$ in Weyl's formula.

For fixed output the unused positions in the two exterior intervals are assigned uniquely. Indeed the first list in \eqref{eq:holes} is nonnegative and the second is $<n$. An omitted position $h$ in $[0,n-1]$ costs at least $n-h$ boxes of $\lambda$ if it belongs to the first list, or $h+1$ boxes of $\mu$ if it belongs to the second. These costs add within each list by summing the corresponding column lengths. Only positions at which both costs are $\le(1-\epsilon)n$ can be ambiguous, and each then costs at least $\epsilon n$. There are at most $2/\epsilon$ such positions. The assignment determines both partitions by sorting the lists. Thus at most $2^{2/\epsilon}$ basis vectors contribute to any output. Cauchy--Schwarz proves \eqref{eq:transfer}.
\end{proof}

\section{Integration by parts and a finite system}\label{sec:fields}

Write $z_s=e^{\ii\theta_s}$, $\rho$ for the Haar eigenangle density, and $\phi=\sum_s\theta_s$ modulo $2\pi$. For a finitely supported vector $g=(g_j)_{j\in\Z}$ of polynomials let
\[
 V_s(g)=\frac1n\sum_j z_s^j g_j,\qquad
 \Dv g=\sum_{i\ne0}\sg(i) C_i g_i .
\]
The mark $j$ is a component index, allowed to be zero. Define
\begin{equation}\label{eq:T}
 (Tg)_i=
 \sum_{\substack{h\ne0\\ ih\ge0\ \text{or}\ \min(|i|,|h|)\le m}}
 C_h g_{i+h}
 +\sum_{h\ne0} A_h g_{i-h},\qquad M=I+T/n .
\end{equation}
The restriction keeps the output finite. In particular, a creation in a fixed input component $j$ splits $j=i+h$ into the new mark $i$ and a variable $h$.

\begin{lemma}[Vector field identities]\label{lem:field}
For $|i|\le m$ one has
\[
 \sum_s z_s^{-i}V_s(g)=(Mg)_i .
\]
The divergence with respect to $\rho$ satisfies
\begin{equation}\label{eq:div}
 (\ii\rho)^{-1}\sum_s\partial_{\theta_s}(\rho V_s(g))=\Dv Mg .
\end{equation}
\end{lemma}

\begin{proof}
On the indicated rows, $C_h+A_{-h}=P_h$ gives the first formula. For the second, logarithmic differentiation of the squared Vandermonde, including the derivative of the individual powers, gives for $j>0$
\[
 \frac{1}{\ii\rho}\sum_s\partial_{\theta_s}(\rho z_s^j)
 = nP_j+\sum_{a=1}^{j-1}P_aP_{j-a}.
\]
Each pair $x,y$ contributes $(x^j-y^j)(x+y)/(x-y)$ before adding $jP_j$. For $j<0$ take the negative conjugate, and for $j=0$ the expression vanishes. The coefficient derivatives of $g_j$ use $\partial_{\theta_s}P_a=\ii a z_s^a$. Separating the terms $a=-j$ gives $\Dv g$ as the leading term in \eqref{eq:div}. The remaining term, multiplied by $n$, is
\begin{equation}\label{eq:reste}
 \sum_{j\ne0}\sg(j)g_j\!\!\sum_{\substack{i+h=j\\ ih>0}}P_iP_h
 +\sum_j\sum_{\substack{a\ne0\\a+j\ne0}}aP_{a+j}\partial_a g_j .
\end{equation}

To identify this with $\Dv Tg$, first replace the two sums in \eqref{eq:T} by multiplication by $P_{j-i}$ for $i\ne j$. For each $j$ sum over $\min(0,j)-R\le i\le\max(0,j)+R$ with $R$ larger than all indices occurring in $g$ in absolute value and larger than $m$. In $\Dv$, the derivatives hitting $P_{j-i}$ contribute only when $j=0$ and then sum to zero. Those hitting $g_j$ give the second sum of \eqref{eq:reste}. In the product terms the involution $i\leftrightarrow j-i$ cancels the opposite signs. This gives the first sum. Upon decomposing $P_{j-i}$, the omitted creation terms have $i,h=j-i$ of opposite signs and both magnitudes $>m$. They cancel by the same involution because $C_i$ and $C_h$ commute. All other nonzero terms are within the chosen interval. This proves the identity off collisions, which suffices for integration against the smooth density $\rho$.
\end{proof}

For a smooth test $f$ of $x=T_m(U)$ and $\phi$, write $x_{-j}=\bar x_j$ and use Wirtinger derivatives $f_{x_j}$. Put
\[
 L_i f=-\sg(i)\sqrt{|i|}\,f_{x_{-i}}\quad(i\ne0),
 \qquad L_0 f=\ii^{-1} f_\phi .
\]
Integration of the product rule in Lemma~\ref{lem:field} gives
\begin{equation}\label{eq:ward}
 \E\left[(\Dv Mg) f+\sum_{|i|\le m}(Mg)_i L_i f\right]=0.
\end{equation}
If $Mg$ were the constant vector $\mathbf e_j$ supported at $j$, this would be a Gaussian integration by parts identity for $j\ne0$, and uniform integration by parts in the determinant angle for $j=0$. We construct all these vectors up to a small residual.

\subsection{Degrees with a marked index}
Use the orthonormal basis $\mathbf e_j e_\alpha$ and define its two weights, including the mark, by
\[
 q_\sigma=\max(\sigma j,0) +\sum_{\sigma h>0}|h|\alpha_h
 \quad(\sigma=\pm1),\qquad q=\max(q_+,q_-).
\]
Thus $q_+$ and $q_-$ refer to the two choices of sign. A creation $j=i+h$ increases both weights by
\begin{equation}\label{eq:change}
 \Delta=\frac{|i|+|h|-|j|}{2}.
\end{equation}
For $ih<0$ this equals $\min(|i|,|h|)$ and is $\le m$ in $T$. An annihilation reverses a splitting, without the restriction in \eqref{eq:T}, and never increases the weights. Let $\Pi$ be projection onto $q\le Q$, where, with $\ell=\log r$,
\begin{equation}\label{eq:Q}
 Q=\left\lfloor n(1-\ell^{-2})\right\rfloor .
\end{equation}
Only sufficiently large $n$ in \eqref{eq:scale} will be considered. The space $\Pi$ has finite rank, and $T\Pi$ is supported on $q\le Q+m$.

\begin{prop}[Approximate inverse]\label{pr:inverse}
Uniformly for $|j|\le m$ there are polynomial vectors $g^{(j)}$ satisfying
\[
 Mg^{(j)}=\mathbf e_j+R^{(j)},\qquad
 \operatorname{supp}R^{(j)}\subset\{Q<q\le Q+m\},
\]
where, for the sum of squared Gaussian norms over components,
\begin{equation}\label{eq:smallR}
 \max_{|j|\le m}\|R^{(j)}\|_G
 \le \exp\left\{-\frac r2(\log r+\log\log r-1)+o(r)\right\}.
\end{equation}
\end{prop}

\section{Inverting the system near degree \texorpdfstring{$n$}{n}}\label{sec:inverse}

We prove Proposition~\ref{pr:inverse}. Let $S$ consist of the entries of $T$ preserving $q$ with nonzero input and output marks. Put $E=T-S$. The operator $S$ is symmetric since every level-preserving creation has its adjoint in $T$.

\begin{lemma}\label{lem:rows}
On level $q$ one has $\|S\|\le q$. For any collection of creation entries between levels at most $Q+m$, let $b_{vu}$ be multipliers on the entries, with $u$ the input and $v$ the output. The resulting matrix has norm at most
\begin{equation}\label{eq:cs}
 \left(2(Q+m)\sup_u\sum_{v}|b_{vu}|^2\right)^{1/2}.
\end{equation}
For a collection of annihilation entries one can use the transposed bound, even if the reversed splits would be excluded from $T$ by the restriction in \eqref{eq:T}.
\end{lemma}

\begin{proof}
Use the Schur test for $S$ with vector $z_\alpha^{-1/2}$ at $(i,\alpha)$. At a positive output mark $i$, an incoming creation of $h>0$ contributes $h\alpha_h$ to the weighted row sum, after division by the weight of the row. Each incoming annihilation corresponds to a split of $i$ into two positive integers and contributes one. The sum is $q_+-i+(i-1)\le q$. For $i<0$ the sum is $q_--1$. Symmetry gives the bound.

For the second assertion, each row of a creation matrix is a sum of terms $\sqrt{|h|\alpha_h}\, b_{vu} f_u$, with at most one input for each $h$. Cauchy--Schwarz bounds the square by
\begin{equation}\label{eq:rowbudget}
 \left(\sum_{h\ \mathrm{used}}|h|\alpha_h\right)
 \sum_{u\ \mathrm{used}}|b_{vu}f_u|^2 .
\end{equation}
The first factor is at most $2(Q+m)$. Sum over the rows. This argument for creations only uses the row labels and degrees, so it applies also to transposed annihilation entries without any bound on the drop.
\end{proof}

\subsection{The weights}
Fix $0<\eta,\delta<1/10$, independent of $n$. At a basis vector $u=(j,\alpha)$ let $H_\sigma$ count the part of $q_\sigma$ carried by indices of magnitude $>m$, including the mark if applicable. Put $L_\sigma=q_\sigma-H_\sigma$. Define
\[
 w(u)=
 \begin{cases}
 (H_{\sg j}+\delta n)/n,&|j|>m/2,\\
 K,&|j|\le m/2 ,
 \end{cases}
\]
where $K$ will be chosen large depending on $\delta,\eta$. The factor $w$ is a weight for the \emph{squared} norm. The exponential weight uses
\begin{align}
 \tau(s)&=\tfrac12(\ell+\log\ell)+\log(1-s)
                   -\tfrac12\log(s+\delta)-\eta ,\label{eq:tau}\\
 \Phi(q)&=r\int_0^{q/n}\tau(s)\,\dd s,\qquad
 W(u)=w(u)^{1/2}e^{\Phi(q)} .\label{eq:W}
\end{align}
We use these on $0\le q\le Q+m$. In this interval $\tau$ is decreasing and $\tau=(1/2+o(1))\ell$ uniformly. Let $N$ denote the diagonal matrix $N(u)=n-q(u)$. On the interval in question $N\ge n/(2\ell^2)$. We regard $W$ as a diagonal matrix.

\begin{lemma}[The weighted bounds]\label{lem:weighted}
For suitable fixed $K$ and large $n$,
\begin{align}
 \|W S W^{-1}\|_{\{q\}}&\le q+o(n/\ell^2),\label{eq:S}\\
 \|N^{-1} W E\Pi W^{-1}\|&\le 1-c_\eta ,
 \label{eq:E}
\end{align}
where $c_\eta>0$. The first estimate is uniform over levels $q\le Q+m$. The second includes output above $Q$.
\end{lemma}

\begin{proof}
For the first bound, a level-preserving split into two nonzero parts preserves the sign of the mark. If both marks have magnitude $>m/2$, the corresponding $H_\sigma$ changes by at most $2m$, since only parts of size at most $m$ are excluded. Thus the weight ratio is $1+O_\delta(m/n)$. Entrywise comparison with the nonnegative matrix $S$ and Lemma~\ref{lem:rows} give the result for this part. For entries incident to a mark of magnitude at most $m/2$ there are $O(m)$ possible splits per input, since $|i|\le |j|$ for a level-preserving split. Apply \eqref{eq:cs} and its transpose to obtain $O_{\delta,K}(\sqrt{mn})=o(n/\ell^2)$.

For \eqref{eq:E} all the estimates below include the factor $N^{-1}$ on the output. The finitely many types of entries treated first have norm $o(1)$.
\begin{itemize}
\item Level-preserving entries incident to zero have at most one such split per input, and the reversed entries obey the transpose bound.
\item For level-decreasing entries with drop at most $m$, the reversed splits have at most $2m$ choices per input, and the exponential weight ratio is at most one. For a larger drop there are $O(n)$ choices but the ratio is at most $\exp(-\min\tau)=r^{-1/2+o(1)}$.
\item For creations with $0<\Delta\le m/2$, there are at most $2m$ choices per input and the exponential weight ratio is at most $r^{1/4+o(1)}$.
\end{itemize}
Indeed \eqref{eq:cs}, with the extra factor $O_{\delta,K}(\ell^2/n)$, gives $o(1)$ in each case. In counting a positive increment $k$, the two possible output marks for $j>0$ are $j+k$ and $-k$. For $j<0$ reflect the signs, and for $j=0$ take $\pm k$.

It remains to consider $m/2<k=\Delta\le m$. At an input of level $q$, put $s=q/n$. For a single choice at each $k$, the sum of the squares of the exponential and denominator factors is bounded by
\begin{align}
 A(q)&=\sum_{m/2<k\le m}
       \frac{\exp(2(\Phi(q+k)-\Phi(q)))}{(n-q-k)^2}\notag\\
 &\le\frac{1+o(1)}{n^2(1-s)^2}
       \frac{m e^{2\tau(s)}}{2\tau(s)}
 \le \frac{e^{-2\eta}+o(1)}{n(s+\delta)} .\label{eq:A}
\end{align}
Here $m/(n-q)=o(1)$, the exponent difference is at most $k\tau(s)/m$, and the geometric sum uses $2\tau(s)\sim\ell$ and $m\ell^{-1}\to\infty$. All errors are uniform. Outputs have $|i|>m/2$. Inputs with $|j|\le m/2$ therefore contribute operator norm at most $C/\sqrt{\delta K}$ by \eqref{eq:cs}, since $w(v)\le2$ and the two choices contribute at most $2A(q)$.

\smallskip
\noindent\textit{Separating the two choices.}
Take now $|j|>m/2$ and write $\sigma=\sg j$. The two splittings are
\[
\begin{array}{c|cc|c}
 &i&h&\text{first factor of \eqref{eq:rowbudget} bounded by}\\
 \hline
 \text{same sign of mark}&j+\sigma k&-\sigma k&L_{-\sigma}(v)\\
 \text{opposite sign of mark}&-\sigma k&j+\sigma k&H_\sigma(v).
\end{array}
\]
The rows are disjoint. In the first case $|i|>m$ and in the second $|i|\le m$. Within each row the sign of the original mark is consequently fixed. This permits the two different bounds in the last column, since the new part in the second case has magnitude $|j|+k>m$.

For a fixed input $u$, abbreviate its masses by $H_\pm,L_\pm$. In the first case $L_{-\sigma}(v)\le L_{-\sigma}+m$ and $w(v)/w(u)=1+O_\delta(m/n)$. In the second case $H_\sigma(v)\le H_\sigma+2m$ and $H_{-\sigma}(v)=H_{-\sigma}$. In fact the new mark in this case has magnitude $k\le m$. Thus, after summing \eqref{eq:rowbudget} over rows, the coefficient of $|f_u|^2$ is bounded by
\begin{align}
 A(q)\left((1+O_\delta(m/n))(L_{-\sigma}+m)
    +(H_\sigma+2m)\frac{H_{-\sigma}+\delta n}{H_\sigma+\delta n}\right)
 &\le A(q)(q+\delta n+O_\delta(m))\notag\\
 &\le e^{-2\eta}+o(1).\label{eq:balance}
\end{align}
The first inequality uses $L_{-\sigma}+H_{-\sigma}=q_{-\sigma}\le q$ and $H_\sigma/(H_\sigma+\delta n)\le1$.
More explicitly the factor multiplying $A(q)$ is at most
\[
 L_{-\sigma}+H_{-\sigma}+\delta n+3m+
 \frac{2m(L_{-\sigma}+H_{-\sigma}+m)}{\delta n}
\]
by bounding the first weight ratio by $1+2m/(\delta n)$. This is where the choice of the sign in $w$ matters. Charging the full degree to each choice separately would double the leading bound. Taking square roots, choosing $K$ sufficiently large and adding the earlier $o(1)$ estimates proves \eqref{eq:E}.
\end{proof}

\begin{proof}[Proof of Proposition \ref{pr:inverse}]
On the range of $\Pi$, put $S_W=WSW^{-1}$. By \eqref{eq:S} and level preservation,
\[
 \|(nI+S_W)^{-1}N\|\le1+o(1).
\]
Combining with \eqref{eq:E}, a Neumann series shows that $\Pi M\Pi$ is invertible there with weighted inverse norm $O_\eta(\ell^2)$. Take
\[
 g^{(j)}=(\Pi M\Pi)^{-1}\mathbf e_j,\qquad
 R^{(j)}=(I-\Pi)E g^{(j)}/n .
\]
The weighted norm of the source is at most $\sqrt K e^{\tau(0)}$ after increasing $K$ if needed. The bound \eqref{eq:E} also applies to the outgoing rows, so
\[
 \|R^{(j)}\|_G\ll_{\delta,\eta,K}
 \ell^2\exp\big(\tau(0)-\Phi(Q)\big).
\]
In \eqref{eq:W} replacing $Q/n$ by $1$ costs $o(r)$, by integration of the logarithm on the omitted interval. Hence
\[
 \frac{\Phi(Q)}r
 =\frac{\ell+\log\ell}{2}-1
    -\frac12\int_0^1\log(s+\delta)\,\dd s-\eta+o(1).
\]
The integral tends to $-1$ as $\delta\downarrow0$. Since $\eta,\delta$ were arbitrary and the unweighted finite inverse is independent of both parameters, \eqref{eq:smallR} follows.
\end{proof}

\section{From the polynomial system to total variation}\label{sec:tv}

Use the product of the complex Ornstein--Uhlenbeck semigroup and circle heat flow. Its generator is
\[
 \Gr f=\sum_{0<|j|\le m}
   (f_{x_jx_{-j}}-x_j f_{x_j})+f_{\phi\phi}.
\]
For derivatives use the Euclidean and Hilbert--Schmidt norms of the gradient and Hessian in real coordinates, including $\phi$.

\begin{lemma}\label{lem:stein}
For smooth $f$ with bounded first two derivatives, at $(x,e^{\ii\phi})=(T_m(U),D)$,
\begin{equation}\label{eq:stein}
 |\E\Gr f|\ \ll\ 
 \sqrt{n(1+\log m)}\,
 \exp\left(-\tfrac r2(\ell+\log\ell-1)+o(r)\right)
 \big(\|\nabla f\|_\infty+\|\nabla^2 f\|_{\mathrm{HS},\infty}\big).
\end{equation}
\end{lemma}

\begin{proof}
Let $R_*=\max_j\|R^{(j)}\|_G$. The row estimate \eqref{eq:rowbudget} gives
$\|\Dv R^{(j)}\|_G\le\sqrt{2(Q+m)}R_*$, since each component contributes a single creation and the mark is then removed. Both degrees for the resulting scalar, and for every component of $R^{(j)}$, are at most $Q+m$. Lemma~\ref{lem:transfer} with $\epsilon=1/(2\ell^2)$ gives, uniformly in $j$,
\[
 \|R^{(j)}\|_U+n^{-1/2}\|\Dv R^{(j)}\|_U
 \le \exp(O(\ell^2)) R_* .
\]
The factor is $\exp(o(r))$.

Apply \eqref{eq:ward} for $g^{(j)}$ with test
$f_j=-\sg(j)f_{x_j}/\sqrt{|j|}$ for $j\ne0$ and $f_0=\ii f_\phi$.
The contributions from the $\mathbf e_j$ sum to $\E\Gr f$. Write $\lambda_j=\max(1,|j|)$. For the residual divergence, Cauchy--Schwarz bounds the error by
\[
 C\|\nabla f\|_\infty
 \left(\sum_{|j|\le m}\frac{\|\Dv R^{(j)}\|_U^2}{\lambda_j}\right)^{1/2}.
\]
For the remaining terms the corresponding bound is
\[
 C\|\nabla^2 f\|_{\mathrm{HS},\infty}
 \left(\sum_{|i|,|j|\le m}
   \frac{\lambda_i}{\lambda_j}\|R_i^{(j)}\|_U^2\right)^{1/2}.
\]
Indeed the passage from real to the signed complex derivatives has bounded operator norm independently of dimension. Now $\lambda_i\le m$ and $\sum_j1/\lambda_j\ll1+\log m$. Use Proposition~\ref{pr:inverse}.
\end{proof}

Let $P_t$ denote the semigroup, so that with $G\sim\gamma_m$ and $g$ an independent real standard normal,
\[
 P_t f(x,\phi)=\E f(e^{-t}x+\sqrt{1-e^{-2t}}G,\phi+\sqrt{2t}\,g).
\]
For $|f|\le1$ the dimension-independent bounds we need are
\begin{equation}\label{eq:smooth}
 \|\nabla P_t f\|_\infty\ll t^{-1/2},\qquad
 \|\nabla^2 P_t f\|_{\mathrm{HS},\infty}\ll t^{-1}
 \qquad (0<t\le1).
\end{equation}
For $t\ge1$ both bounds can be replaced by $O(e^{-t})$. To verify the first two inequalities, differentiate the Gaussian kernels in the real coordinates. After taking out the scale factors $O(t^{-1/2})$ per derivative, the entries are inner products with the first or second Hermite polynomials in independent real standard normals. In the second case these are $g_i g_j$ for $i<j$ and $g_i^2-1$ on the diagonal, with off-diagonal entries counted twice. Bessel's inequality gives \eqref{eq:smooth}. For large $t$, derivatives in $x$ have a factor $e^{-t}$, and pure circle derivatives have the same decay by the Fourier series of the circle heat kernel.

A cutoff will let us stop the integral of the second derivative estimate before its singular endpoint.

\begin{lemma}[Small times]\label{lem:cut}
There is a smooth function $\chi$ of the angles, $0\le\chi\le1$, with
\[
 \PP(\chi\ne1)\le C m e^{-c r^2},
 \qquad
 \left|\E\big[\chi\,\Gr P_t f(T_m(U),\phi)\big]\right|
 \le C n^C t^{-1/2}
\]
for $0<t\le1$ and $|f|\le1$, with absolute constants.
\end{lemma}

\begin{proof}
On the indices $|i|,|j|\le m$ put $A_{ij}=n^{-1}\sum_s z_s^{j-i}$. Then
\[
 \|A-I\|_{\op}\le n^{-1}\sup_\theta
 \left|\sum_{0<|h|\le2m}P_h e^{\ii h\theta}\right|
\]
by compression of multiplication on the circle. At a fixed $\theta$ the real sum on the right before division by $n$ has moment generating function bounded by $\exp(Ct^2m^2)$ at argument $t\in\mathbb R$. Indeed, write its exponential as the squared modulus of the exponential of the positive-frequency sum multiplied by $t$, then use the holomorphic assertion in Lemma~\ref{lem:transfer}. Taylor polynomials converge uniformly for fixed $n,m$ on the angle torus and in Gaussian squared norm. The Gaussian expectation is explicit. A grid of $O(m)$ points controls the supremum to a factor two by Bernstein's inequality for trigonometric polynomials. Thus the probability that $\|A-I\|_{\op}>1/4$ is $O(m e^{-c r^2})$.

Choose a smooth cutoff equal to one for $\|A-I\|_{\op}\le1/4$ and zero for $\|A-I\|_{\op}\ge1/2$, with bounded Lipschitz constant in Frobenius norm. One can convolve a piecewise linear cutoff of the operator norm, constant up to $5/16$ and beyond $7/16$, with a smooth probability density supported in a Frobenius ball of radius $1/32$. Use its composition with $A$ for $\chi$.

For $|j|\le m$ use the field $V$ with coefficients $\chi A^{-1}\mathbf e_j$ on these marks and zero elsewhere, extended by zero where necessary. Its velocity on a function of the observations, with derivatives divided by $\ii$, is precisely $\chi L_j$ by the defining Gram matrix. Its weighted divergence is bounded by $C n^C$ pointwise. Indeed the coefficients and their angle derivatives have polynomial bounds by $\|A^{-1}\|_{\op}\le2$, the inverse derivative rule and $|\partial_{\theta_s}A_{ij}|\le2m/n$. For the density term the quotient $(x^j-y^j)/(x-y)$ on $\T$ has magnitude at most $|j|$, also for negative $j$. This removes the collision singularities just as in Lemma~\ref{lem:field}. The product rule therefore yields
\[
 |\E[\chi L_j F]|\le C n^C \|F\|_\infty
\]
for every smooth $F$ of the observations. Apply this to one derivative of $P_t f$ in each second derivative of $\Gr P_t f$. The first-order coefficients on the trace image have polynomial size. Equation~\eqref{eq:smooth} proves the claim.
\end{proof}

\begin{proof}[Proof of the comparison bound]
Take smooth compactly supported $f$ in the Euclidean variables with $|f|\le1$, periodic in $\phi$. Set $t_0=e^{-r^2}$. Removing $\chi$ at both endpoints of $[0,t_0]$ and integrating Lemma~\ref{lem:cut} costs at most
\[
 |\E f(T_m(U),\phi)-\E P_{t_0} f(T_m(U),\phi)|
 \le C m e^{-c r^2}+C n^C e^{-r^2/2}.
\]
This is $\exp(-\Omega(r^2))$ in \eqref{eq:scale}. On $[t_0,\infty)$ integrate \eqref{eq:stein} with \eqref{eq:smooth} and the large-time bound. The derivative integral is $O(1+r^2)$. The limiting semigroup average is $\int f\,\dd(\gamma_m\otimes\nu)$. As $\log n=\log m+o(r)$, this proves
\begin{equation}\label{eq:upperend}
 d_J\le\exp\left(\frac12\log m-\frac r2(\log r+\log\log r-1)+o(r)\right).
\end{equation}
Smooth tests suffice by regularity of finite Borel measures. Together with \eqref{eq:br}, proved next, this is \eqref{eq:rate}.
\end{proof}

\section{The scale of the Fourier coefficient}\label{sec:saddle}

We give a relative estimate for $B$, since its subexponential factors matter in the bounded-$B$ regime. Define $\xi>0$ and $J$ by
\begin{equation}\label{eq:xi}
 \sum_{j=1}^m(e^{\xi j/m}-e^{-\xi j/m})=n,\qquad
 J=\sum_{j=1}^m\frac{e^{\xi j/m}+e^{-\xi j/m}-2}{j}.
\end{equation}
The first equation has a unique solution by monotonicity.

\begin{lemma}\label{lem:saddle}
In \eqref{eq:scale},
\[
 \xi=\log r+\log\log r+o(1),\qquad J\sim r,\qquad
 B=(1+o(1))\frac{\exp(2H+J-r\xi)}{m\sqrt{2\pi r}}.
\]
In particular \eqref{eq:br} holds and $|\log B|=o(\log m)$.
\end{lemma}
\begin{proof}
The geometric series in \eqref{eq:xi} first places $\xi$ between $\ell/2$ and $2\ell$ for large $n$, and then gives $e^\xi/\xi\sim r$. Thus $\xi=\log r+\log \xi+o(1)$, first giving $\xi\sim\log r$ and then the claimed expansion. The part of $J$ from $j\le m/2$ is $O(\xi e^{\xi/2})=o(r)$ by the mean value theorem. On $j>m/2$ the positive exponential has all but a vanishing fraction of its mass at $j/m$ tending to one, which gives $J\sim r$.

Let $S=\sum_{j=1}^m j(N_j^+-N_j^-)$, with independent Poisson variables of means $e^{\pm\xi j/m}/j$. Then $\E S=n$, $\operatorname{Var} S\sim m^2r$ by the same concentration, and exponential tilting gives
\[
 B=e^{2H+J-r\xi}\PP(S=n).
\]
For $\varphi(x)=\E\exp(\ii x(S-n)/m)$ we have
\[
 |\varphi(x)|=\exp\left\{-\sum_{j=1}^m
 (e^{\xi j/m}+e^{-\xi j/m})\frac{1-\cos(jx/m)}j\right\}.
\]
For $|x|\le1$ this is bounded by $e^{-crx^2}$, and $\varphi(t/\sqrt r)\to e^{-t^2/2}$ for each fixed $t$. Indeed the sum of the third absolute powers of the scaled jump sizes times their intensities is $O(r^{-1/2})$.

On $1\le |x|\le\pi m$, the first $\lfloor m/2\rfloor$ terms give a bound $C/(1+x^2)$. To see this, split the cosine sum at $m/|x|$ and bound its tail by summation by parts, using $|\sum_{j=a}^b e^{\ii j x/m}|\le C m/|x|$. The last $M_0=\lfloor m/\xi\rfloor$ terms each have intensity at least $cr/M_0$. For $|t|\le\pi$,
\[
 1-\left|M_0^{-1}\sum_{j=1}^{M_0}e^{\ii jt}\right|
 \ge c\min(1,M_0^2 t^2).
\]
For $M_0|t|\le4$, expand one minus the squared modulus by averaging $1-\cos((i-j)t)$ over pairs, using differences between $M_0/4$ and $M_0/2$. Otherwise use the geometric sum and $\pi/4<1$. With $t=x/m$ this gives an additional factor $e^{-cr/\xi^2}$ on the whole outer interval. Its integral together with the first bound is $o(r^{-1/2})$. Fourier inversion with measure $\dd x/(2\pi m)$ now gives the formula. Use $H=\log m+O(1)$ for the last assertions.
\end{proof}

\section{A moment formula with winding number}\label{sec:moment}

We next prove \eqref{eq:moments}. Write
\[
 c(z)=b(z)^{-1},\qquad C(z)=(1-z)(1-z^{-1}),\qquad
 a_0(z)=\exp\big(h(z^{-1})-h(z)\big).
\]
Each contour integral uses positive orientation and measure $\dd z/(2\pi\ii z)$. For $p\ge q\ge0$ set $d=p-q$. Conjugation will give $p<q$.

Introduce $p$ labels $u_i$ of sign $+1$ and $q$ labels $v_j$ of sign $-1$, called external. For each integer $l\ge0$ introduce $l$ internal labels $y_j$ of sign $+1$ and $l+d$ internal labels $x_i$ of sign $-1$. Thus the two signs occur equally often, $p+l$ times each. All labels are complex integration variables. Write $\sigma_z$ for the sign and put
\[
 C_{zw}(t)=
 \begin{cases}
 C(t),&z,w\ \text{both internal},\\
 c(t),&\text{otherwise}.
 \end{cases}
\]
For $I_l$ integrate the expression below over all labels. The second product uses each unordered pair once.
\begin{equation}\label{eq:integrand}
 \prod_z z^{n\sigma_z}\,
 \prod_{\{z,w\}} C_{zw}(z/w)^{\sigma_z\sigma_w}.
\end{equation}
Use the unit circle for external labels, a common smaller radius for the $y$'s and a common larger radius for the $x$'s. Inversion symmetry makes the order in a pair immaterial.

\begin{lemma}[Integral expansion]\label{lem:expansion}
With $Y$ as in Theorem~\ref{th:quant},
\begin{equation}\label{eq:series}
 B^{(p+q)/2}\E Y^p\overline Y^{\,q}
    =\sum_{l\ge0}\frac{I_l}{l!(l+d)!}.
\end{equation}
For Gaussian input $X(G)$ the unnormalized moment is zero if $p\ne q$, and equals $I_0$ if $p=q$.
\end{lemma}

\begin{proof}
For fixed external labels put
\[
 a(w)=\prod_{i=1}^p a_0(w/u_i)\prod_{j=1}^q a_0(w/v_j)^{-1},
 \qquad
 \beta(w)=\prod_{i=1}^p b(w/u_i)\prod_{j=1}^q b(w/v_j)^{-1}.
\]
For a symbol $f$, use coefficients $f_j=[w^j]f$ and $D_n(f)=\det(f_{i-j})_{0\le i,j<n}$. In \eqref{eq:X} put $z=1/u_i$ for each copy of $X$, and use $z=1/v_j$ before conjugation for each copy of $\bar X$. The matrix expectation, including the determinant powers and signs, gives
$(-1)^{nd}D_n(w^{-d}a)$ by Weyl integration and expansion of the two alternants. The logarithm of $a$ has zero constant coefficient and the ratio of its negative to positive exponential factors is $\beta$. Its Szeg\H{o} factor is
\[
 E(a)=\exp\left(\sum_{k\ge1} k(\log a)_k(\log a)_{-k}\right)
 = e^{-(p+q)H}
 \prod_{\{z,w\}\ \mathrm{external}} c(z/w)^{\sigma_z\sigma_w}.
\]
This cancels the normalization $e^{(p+q)H}$ and supplies the external pairs. The same factor arises by Gaussian integration without a determinant insertion. Rotation invariance for Gaussian input forces the unbalanced moments to vanish.

\smallskip
\noindent\textit{The finite minor.}
Use $\mathsf H(f)_{ij}=f_{i+j+1}$ for $i,j\ge0$, $\tilde f(w)=f(w^{-1})$ and
\[
 \mathsf K=\mathsf H(\beta)\mathsf H(\widetilde{1/\beta}),
 \qquad A_{a j}=\beta_{a-j}\quad(a\ge0,\ 0\le j<d).
\]
In this paragraph let $Q_0$ project onto indices $\ge n+d$ and let $R_0$ restrict to rows $n,\ldots,n+d-1$. The Borodin--Okounkov identity \cite{BO} and the winding number formula in \cite[Theorems 1.1--1.3, equation (3)]{BW} give
\begin{equation}\label{eq:fred}
 \frac{(-1)^{nd}D_n(w^{-d}a)}{E(a)}
 =\det\begin{pmatrix}
    R_0 A&-R_0\mathsf K Q_0\\
    Q_0 A&I-Q_0\mathsf K Q_0
 \end{pmatrix}.
\end{equation}
The bottom block acts on the range of $Q_0$. Indeed its Schur complement gives $R_0(I-\mathsf K Q_0)^{-1}A$, with the determinant of the bottom block accounting for $D_{n+d}(a)/E(a)$. For $d=0$ only the bottom block occurs. To remove the invertibility hypothesis in the winding formula, multiply $\log a$ by a complex parameter. The identity holds near zero and extends analytically to one, since the Hankel coefficients decay exponentially locally uniformly in that parameter. All symbols here are exponentials of Laurent polynomials.

\smallskip
\noindent\textit{Expansion and signs.}
First compress the tail to indices through $N$. The compressed determinants converge uniformly in the external labels as $N\to\infty$. Indeed on fixed separated circles of radii $R>1$ and $R'<1$ the entries of $\mathsf K$ are bounded by $C R^{-a}(R')^k$ in row $a$, column $k$, and the $d$ columns of $A$ decay geometrically. The entrywise absolute sum bounds the trace norm. The minor expansions converge absolutely and uniformly too, by factoring these geometric bounds from the rows and columns, using Hadamard's inequality and summing the products over unordered indices (with a divisor $l!$). This justifies the expansion before moving any contours.

Expand in the tail indices, choosing $l$ of them, $k_1,\ldots,k_l\ge n+d$. The retained rows are indexed by $a=n,\ldots,n+d-1,k_1,\ldots,k_l$. The extra columns after $A$ have entries
\[
 -\mathsf K_{a,k_j}
 =-\iint \frac{\beta(x)}{\beta(y)}
     x^{-a} y^{k_j}\frac{y}{x-y}\,\dl{x}\dl{y}.
\]
This follows by summing a geometric series. Use one $x$-integration also for each column of $A$. Antisymmetrize the $l+d$ variables $x_i$ in the determinant expansion, dividing by $(l+d)!$. Sum the tail indices without ordering and divide by $l!$, since repetitions give zero and a common permutation of the corresponding rows and columns leaves the minor unchanged. Apart from $\prod_i\beta(x_i)/\prod_j\beta(y_j)$, the resulting integrand is
\begin{equation}\label{eq:twoD}
 (-1)^l\prod_{j=1}^l y_j
 \det\left[x_i^{-n-a},\,\frac{(y_j/x_i)^{n+d}}{1-y_j/x_i}\right]
 \det\left[x_i^a,\,\frac1{x_i-y_j}\right],
\end{equation}
where in each determinant the first $d$ columns use $0\le a<d$ and the remaining columns use $1\le j\le l$. The sums giving \eqref{eq:twoD} converge absolutely on these separated circles.

Factor $x_i^{-n-d+1}$ out of every row of the first determinant and $y_j^{n+d}$ from its last $l$ columns. Reversing its first $d$ columns gives the second determinant. Their common determinant squared is
\[
 \frac{\Delta(x)^2\Delta(y)^2}{\prod_{i,j}(x_i-y_j)^2}.
\]
For example, multiply each row by $\prod_j(x_i-y_j)$ and use the polynomial basis consisting of the monic multiples $x^a\prod_j(x-y_j)$ and the $l$ polynomials $\prod_{k\ne j}(x-y_k)$. Evaluation at the $y$'s gives the latter coefficient determinant up to sign. Since $C(t)=-(t-1)^2/t$, \eqref{eq:twoD} equals
\[
 \prod_i x_i^{-n}\prod_j y_j^n
 \frac{\prod_{i<i'} C(x_i/x_{i'})\prod_{j<j'} C(y_j/y_{j'})}
      {\prod_{i,j} C(x_i/y_j)} .
\]
The sign is $(-1)^{l+d(d-1)/2}$. The factors involving $\beta$ supply all pairs with exactly one internal label. This proves \eqref{eq:series} by the Fredholm expansion. The estimates below also justify absolute summation after integration over external labels.
\end{proof}

\section{Pairings in the moment expansion}\label{sec:pairings}

All estimates in this section are in \eqref{eq:scale}, with $p,q$ fixed. Write $\theta(z,w)\in[0,\pi]$ for angular distance and $\rho_*(z,w)=m^{-1}+\theta(z,w)$.

\begin{lemma}\label{lem:circles}
If $|\log|z/w||\le\ell/m$, then uniformly
\begin{equation}\label{eq:bds}
 |b(z/w)|\le m^{o(1)}\rho_*(z,w)^{-2},\qquad
 |c(z/w)|\le m^{o(1)}\rho_*(z,w)^2 .
\end{equation}
When $\theta(z,w)\ge m^{-1/3}$ one also has
\begin{equation}\label{eq:replace}
 C(z/w)b(z/w)=1+O(m^{-2/3+o(1)}).
\end{equation}
\end{lemma}
\begin{proof}
Write $t=z/w$, $\theta=\theta(z,w)$ and $g(t)=(1-t)e^{h(t)}$. For $\theta\ge1/m$ the logarithm of $g$ on the unit circle given by the tail of the logarithmic series has size $O(1/(m\theta))$, by summation by parts. Continue radially using $g'(t)/g(t)=-t^m/(1-t)$. This costs $O(r/(m\theta))$, since the integral of the $m$th power of the radius over this range is $O(r/m)$. Apply the same estimate to $1/t$. Thus $g(t)g(1/t)=C(t)b(t)$ gives \eqref{eq:replace}. For these angles $|C(t)|$ is between constant multiples of $\theta^2$ and $(1+\ell)^2\theta^2$. As $r=o(\log m)$, the logarithm bound also gives \eqref{eq:bds}. For $\theta<1/m$, compare $h(t)$ and $h(1/t)$ with $H$. Moving in angle on the unit circle costs $O(1)$, and the radial change is $O(r)$ by integrating $\sum_{j=1}^m |t|^{j-1}$. This proves the remaining bounds.
\end{proof}

\subsection{The tail of the Fredholm series}
We may assume $p+q>0$. For $l>q$, keep the external contours on the unit circle and use radii $e^{\ell/m}$ for $x$ and $e^{-\ell/m}$ for $y$. For a pointwise comparison of the pair factors only, give the external labels distinct auxiliary radii $e^{c_j/m}$, with $c_j$ fixed distinct numbers in $[-1,1]$. Keep the internal points unchanged. In the comparison configuration, each external distance to any other point is between a constant times $\rho_*$ and $O((1+\ell)\rho_*)$. Thus \eqref{eq:bds} bounds the product of absolute pair factors by $m^{o(1)(1+l)}$ times that for $C$ everywhere on the comparison configuration. The $o(1)$ is uniform in $l$, since only $O_{p,q}(1+l)$ pairs change.

Let $P=p+l$. On the comparison configuration call the positive points $s_i$ and negative points $t_j$. Cauchy's determinant identity gives the absolute product for $C$ exactly as
\begin{equation}\label{eq:cauchy}
 \left(\prod_{i=1}^P |s_i t_i|\right)
 \left|\det\left(\frac1{s_i-t_j}\right)_{i,j=1}^P\right|^2
 \le e^{O(P\ell/m)}P!\sum_{\pi\in S_P}\prod_{i=1}^P|s_i-t_{\pi(i)}|^{-2}.
\end{equation}
Each matched kernel integrates to $O_{p,q}(m)$ by radial separation. The original monomial powers contribute $e^{-(2l+d)r\ell}$. Hence
\begin{equation}\label{eq:tail}
 \frac{|I_l|}{l!(l+d)!}
 \le\frac{(p+l)!^2}{l!(l+d)!}\,
 m^{q-l+\epsilon_m(1+l)},\qquad \epsilon_m\to0 .
\end{equation}
This also bounds the integral of the absolute value on the stated contours. The factorial quotient is $O_{p,q}((1+l)^{p+q})$, so the sum for $l>q$ is $O(m^{-1+o(1)})$. The same bound holds after division by $B^{(p+q)/2}$ by Lemma~\ref{lem:saddle}.

\subsection{The finite terms}
For each $0\le l\le q$ move all positive points to radius $e^{-\ell/(2m)}$ and all negative points to $e^{\ell/(2m)}$. Only internal opposite pairs can produce poles in the punctured plane, and they remain separated. Now the monomial powers have modulus $e^{-Pr\ell}=m^{-P+o(1)}$. As above use distinct auxiliary shifts of order $1/m$ for the external radii in the absolute bound. Returning to the actual angles, the modulus of \eqref{eq:integrand} is bounded by
\begin{equation}\label{eq:dom}
 m^{-P+o(1)}\sum_{\pi\in S_P}
 \prod_{i=1}^P\rho_*(s_i,t_{\pi(i)})^{-2}.
\end{equation}
Here and below the variables in the integrand have their actual radii. The comparison shifts serve only to prove \eqref{eq:dom}.

For a matching $\pi$ let its region consist of configurations with
\[
 \theta(s_i,t_{\pi(i)})\le m^{-2/3}\quad\text{for all }i,\qquad
 \theta(s_i,s_j)\ge4m^{-1/3}\quad\text{for all }i\ne j.
\]
These regions are disjoint. The term for $\pi$ in \eqref{eq:dom} integrates to $O(m^{-1/3+o(1)})$ outside its region. Indeed each individual kernel has integral $O(m)$ and integral $O(m^{2/3})$ off its prescribed arc. Once the negative angles are integrated out, excluded close positive angles account for a fraction $O(m^{-1/3})$.

On the region of $\pi$, consider two different matched pairs. In the four factors between them one may replace $c$ by $C$ with relative error $O(m^{-2/3+o(1)})$ by \eqref{eq:replace}. If each negative point is then identified with its positive partner in these four factors, their product is one. This identification makes relative error $O(m^{-1/3})$, since the displacements are $O(m^{-2/3}+\ell/m)$ and the logarithmic derivatives are $O(m^{1/3})$ along the short paths. It follows that on this region the integrand equals the product of its individual pair integrands with relative error $O(m^{-1/3+o(1)})$. The isolated product, retaining all monomial powers, satisfies the single matching bound in \eqref{eq:dom}, by \eqref{eq:bds} and separation of the internal opposite radii. We can therefore extend each isolated product integral to the full contours, with total error $O(m^{-1/3+o(1)})$.

\subsection{Evaluation}
For a matched positive and negative variable $s,t$ the monomial is $(s/t)^n$. If either is external, the other factor is $b(s/t)$ and the pair integral is $B$ by symmetry. If both are internal, then $|s/t|<1$ and
\[
 C(s/t)^{-1}=-\sum_{a\ge1}a(s/t)^a .
\]
The integral is zero. A nonzero matching thus pairs all $l$ internal positive variables with external negatives and all $l+d$ internal negatives with external positives. There remain $j=q-l$ external pairs. The number of matchings is
$\binom pj\binom qj j!\,l!(l+d)!$. Consequently, after the normalization in \eqref{eq:series},
\[
 \E Y^p\bar Y^{\,q}
 =\sum_{j=0}^q\binom pj\binom qj j! B^{(p+q)/2-j}
   +O(m^{-1/3+o(1)}).
\]
The sum is the mixed moment of $Z+\sqrt B$. For Gaussian input only the external pairs occur, giving $p!$ for $p=q$ after normalization, up to the same error. This proves \eqref{eq:moments} and completes the proof of Theorem~\ref{th:quant}.

\section{The logarithmic rate below the threshold}\label{sec:rates}

We prove Theorem~\ref{th:allrates}. Write
\[
 L=\log m,\qquad R=r\log r,\qquad
 F=r(\log r+\log\log r-1)-L.
\]
It suffices to consider subsequences on which $m\log n/(n\log\log n)$ has a limit $\beta\in[0,1]$. In all cases $r\to\infty$ and $\log n=O(r\log r)$. When $\beta=1$, \eqref{eq:scale} holds and $F/r=-1-t_n+o(1)$, by the computation for \eqref{eq:location} without requiring $t_n$ bounded. Thus $F\gg r$ and $\log B=-F+o(r)$. The H\"older argument for Corollary~\ref{cor:rate}, now dividing by $F$ instead of $r$, proves the assertion. For $\beta<1$ we have $L/R\to\beta$, so $F\sim(1-\beta)R$. In particular a loss of $\exp(o(R))$ is harmless in these cases.

\subsection{Upper bound when \texorpdfstring{$\beta<1$}{beta is less than one}}
We record explicitly how to use the finite system when $m$ may be small. Keep \eqref{eq:Q} but use the simpler weight
\[
 W_0(u)=\exp\left(\frac{q(u)}{m}(\ell/2-4\log\ell)\right).
\]
It is constant on each level. Thus $S$ has norm at most $q$ at that level. On the range of $\Pi$ there are at most $2m$ level-increasing splits per input and their weight ratios are at most $\sqrt r/\ell^4$. By \eqref{eq:cs} their contribution to $\|N^{-1} W_0 E\Pi W_0^{-1}\|$ is
\[
 O\left(\frac{\ell^2}{n}\sqrt{nm}\frac{\sqrt r}{\ell^4}\right)=o(1).
\]
Reversed splits of drop $\le m$ cost $O(\ell^2/\sqrt r)$, those of larger drop cost $O(\ell^6/\sqrt r)$, and the entries to or from mark zero preserving the level cost $O(\ell^2/\sqrt n)$. These estimates include all output rows. The same inverse argument gives
\[
 R_*\le O(\ell^2\sqrt r)\exp\left(-\frac Qm(\ell/2-4\log\ell)\right)
       =\exp(-R/2+o(R))
\]
as an upper bound. The proof of Section~\ref{sec:tv} uses only the degree restriction, this residual norm, and $\log n=o(r^2)$ for the small-time error. It gives $d_J\le\exp((L-R)/2+o(R))$.

\subsection{Lower bound when \texorpdfstring{$0<\beta<1$}{the ratio has a positive limit below one}}
Here $r=o(L)$ and $R/L\to 1/\beta$. The proof of Lemma~\ref{lem:saddle} still gives $\log B=L-R+o(R)$, since $m$ grows faster than every fixed power of $r$. We keep the original radial factors in the moment calculation. The bounds in Lemma~\ref{lem:circles} hold since $r=o(L)$. For $p=1,q=0$, the $l=0$ integral is exactly $B$. As in \eqref{eq:tail}, the sum of the absolute values for $l\ge1$ is bounded by
\[
 \sum_{l\ge1}(l+1)\exp\big((1+l)L-(2l+1)R+o(R)(1+l)\big)=o(B).
\]
Thus $\E[\bar D X(T_m(U))]=(1+o(1))B$.

For $p=q=k$ fixed, the integral for each $0\le l\le k$ is at most
$\exp((k+l)(L-R)+o(R))$ in absolute value by \eqref{eq:cauchy} with the contours of Section~\ref{sec:pairings} for the finite terms. For $l>k$ the bound after the factorials is
\[
 O_k\big((1+l)^{2k}\big)
 \exp\big((k+l)L-2lR+o(R)(1+l)\big).
\]
Subtracting $k(L-R)$ from the exponent leaves $l(L-R)-(l-k)R+o(R)(1+l)$, so this tail is negligible compared with $B^k$. In both series the small errors are uniform in $l$ as in \eqref{eq:tail}. Consequently $\E |X(T_m(U))/\sqrt B|^{2k}\le \exp(o(R))$. Under the second law in \eqref{eq:tv} the absolute moments are identical and the determinant correlation vanishes. H\"older's inequality gives
\[
 (1+o(1))\sqrt B\le \exp(o(R))(2d_D)^{1-1/(2k)} .
\]
Letting $k$ increase after taking the logarithmic limit gives the matching bound.

\subsection{Lower bound when \texorpdfstring{$\beta=0$}{beta is zero}}
Here $L=o(R)$. A holomorphic polynomial suffices. Let $\mathcal A$ be any set of multiplicity vectors on $1,\ldots,m$ with weighted degree $n$ and common ordinary degree $d$. Set
\[
 P=\sum_{\alpha\in\mathcal A}z_\alpha^{-1},\qquad
 f=\sum_{\alpha\in\mathcal A}(-1)^{n-d}\frac{\prod_{j=1}^m P_j^{\alpha_j}}{z_\alpha}.
\]
Then $\|f\|_G^2=P$ and $\E[\bar D f(U)]=P$. Indeed $\det U$ is the elementary symmetric function of degree $n$, with coefficient $(-1)^{n-d}/z_\alpha$ on these power sums. The Hall pairing is exact at weight $n$, since every partition of $n$ has at most $n$ parts. For every fixed $k\ge1$ we have
\begin{equation}\label{eq:holop}
 \|f(U)\|_{2k}\le \|f(G)\|_{2k}\le k^{d/2}\sqrt P ,
\end{equation}
where $f(G)$ uses the Gaussian power sums. The first bound applies Lemma~\ref{lem:transfer} to $f^k$. For the second, a degree-$d$ holomorphic polynomial in standard complex Gaussians is the contraction of a symmetric tensor $A$ with $G^{\otimes d}$, of squared Gaussian norm $d!\|A\|^2$. The tensor for $f^k$ is the orthogonal symmetrization of $A^{\otimes k}$, so use $(kd)!/(d!)^k\le k^{kd}$.

We may pass to a further subsequence on which $m$ is bounded or tends to infinity. For bounded $m$ take $\lfloor n/m\rfloor$ parts equal to $m$ and one part of size the remainder if positive. The singleton so obtained has $\log P\ge-R-O(r)$, by $z_\alpha\le m^d d!$. For $m\to\infty$, fix $0<\epsilon<1/4$, let $d=\lceil(1+\epsilon)r\rceil$ and use all such vectors of length $d$. Choose $d$ integer centers, each $\lfloor n/d\rfloor$ or $\lceil n/d\rceil$, summing to $n$. All intervals of radius $b_0=\lfloor\epsilon m/8\rfloor$ about these centers lie in $[1,m]$ for large $n$. Among ordered choices, at least $(2b_0+1)^d/(2db_0+1)$ sum to $n$. Indeed the count is maximal at the sum of the centers, by symmetry and unimodality of the convolution of the centered interval indicators. Inductively, convolution with an interval preserves this property by taking successive differences of the sliding sums. Therefore
\[
 P=\frac{1}{d!}\!\!\sum_{\substack{1\le j_1,\ldots,j_d\le m\\ \sum j_i=n}}
     \frac1{j_1\cdots j_d}
 \ge\frac{(2b_0+1)^d}{d!\,m^d(2db_0+1)} .
\]
It follows that $\log P\ge-(1+\epsilon)R-o(R)$, since $\log m=o(R)$ and $d=O(r)$. Applying H\"older as before to $\bar D f/\sqrt P$ and using \eqref{eq:holop} gives
$\sqrt P\le 2^{1/(2k)} k^{d/2}(2d_D)^{1-1/(2k)}$.
First let $n$ tend to infinity, then $k$ to infinity and $\epsilon$ to zero. This proves the lower bound for $d_D$ and finishes Theorem~\ref{th:allrates} by \eqref{eq:tv}.

\section{Locating the window}\label{sec:center}

Write $L_2=\log\log n$. Equation~\eqref{eq:location} and positivity bracket $m_*$ between the rounded values $(n/\log n)(L_2-1\pm\varepsilon)$ for any fixed $\varepsilon>0$ and all large $n$. In particular $m_*$ satisfies \eqref{eq:scale}.

\begin{lemma}\label{lem:tuning}
If \eqref{eq:scale} holds and $j\log n/m\to t$ for integers $j$ and finite $t$, then
\[
 \frac{B(n,m+j)}{B(n,m)}\to e^t .
\]
Consequently $B(n,m_*)\to1$, and $B(n,m)\to e^t$ is equivalent to $(m-m_*)/w_n\to t$ for finite $t$. The equivalence extends to $t=\pm\infty$.
\end{lemma}
\begin{proof}
The exponent $2H+J-r\xi$ in Lemma~\ref{lem:saddle} is the minimum over real $s$ of
\[
 \sum_{a=1}^m(e^{sa}+e^{-sa})/a-ns,
 \qquad\text{attained at }s=\xi/m .
\]
Evaluate the added or removed terms at both minimizers to bound the change of minimum from both sides. At either minimizer, uniformly on these terms, $(e^{sa}+e^{-sa})/a\sim(\log n)/m$ since $e^\xi\sim r\xi\sim\log n$ and $\xi/\log n\to0$. The prefactors have ratio tending to one. Apply the result to $j=-1$ at $m_*$ and use the definition of $m_*$. For the remaining assertions sandwich $m$ between indices corresponding to fixed offsets on the $w_n$ scale, using monotonicity in $m$.
\end{proof}

\subsection{Comparison with the coarser centering}
Let $\psi_*(x)>1$ solve $z-\log z=x$ for $x>1$ and put $\zeta=\psi_*(\log r)$. In \eqref{eq:scale},
\begin{equation}\label{eq:sharpB}
 \log B=\log m-r\left(\zeta-1-\frac1\zeta
                     -\frac2{\zeta^2}+O(\zeta^{-3})\right).
\end{equation}
Indeed the first sum in \eqref{eq:xi} divided by $m$ is $e^\xi/\xi+O(1/\xi+e^\xi/m)$ by integral comparison. Hence $\xi=\zeta+O(1/(r\xi)+\xi/m)$. For $J$, the part from $j\le m/2$ is $O(\xi e^{\xi/2})$ and the rest is
\[
 \int_{1/2}^1 e^{\xi s}\frac{\dd s}{s}+O(1+e^\xi/m)
 =\frac{e^\xi}{\xi}\left(1+\frac1\xi+\frac2{\xi^2}
                              +O(\xi^{-3})\right)+O(1+e^\xi/m).
\]
Use three integrations by parts and then Lemma~\ref{lem:saddle}.
If $\log n/r=L_2-1+a/L_2^2$ with $a$ bounded, expansion of the defining equation gives
\[
 \zeta=L_2+L_2^{-1}+\tfrac32 L_2^{-2}+O(L_2^{-3}),\qquad
 \frac{\log B}r=\frac{a+1/2}{L_2^2}+O(L_2^{-3}).
\]
Here $\log r=L_2-\log L_2+L_2^{-1}+\tfrac12 L_2^{-2}+O(L_2^{-3})$. Bracketing first with $a=-1,0$ and then using $B(n,m_*)\to1$ gives
\[
 m_*=\frac n{\log n}\left(L_2-1-\frac1{2L_2^2}+O(L_2^{-3})\right).
\]
In particular the rounded value $(n/\log n)(L_2-1)$ is on the side $B\to\infty$.

\subsection{What has to be controlled}
For $B\to\lambda\in(0,\infty)$ the moment calculation gives lower bounds on all the distances. A statistic can lose information. To prove the upper bounds we compare the full density with a function of $X$. We use two different cutoffs. One restricts an inverse Fourier integral in localized coordinates. We remove it by controlling translations of the trace law. The other truncates a limiting likelihood at height $H_0$ and is removed by a first moment argument. No exponential moment bound for $X$ will be used.

In the rest of the proof we assume \eqref{eq:scale}. Write $\|\cdot\|_{\rm var}$ for the norm of a signed or complex measure, the supremum of absolute integrals over tests bounded by one. For two probabilities it is twice their total variation distance. Write $O(m^{-\infty})$ for an estimate $O_C(m^{-C})$ for every fixed $C>0$. Constants in such estimates are uniform in the variables explicitly being bounded.

\section{A quantitative bound for smoothing the phase}\label{sec:phasereg}

This section allows a small randomization of the determinant. We need an error smaller than every fixed power of $B$ when $B\to0$ in \eqref{eq:scale}. A direct inverse of the trace Gram matrix gives a weaker estimate. We use it only on the residual of Proposition~\ref{pr:inverse}.

\begin{lemma}\label{lem:phase}
Let $\mathbb P_*$ be the joint law of $(T_m(U),\phi)$ with $\phi=\arg D$, viewed on $\C^m\times(\mathbb R/2\pi\Z)$. Write $\mathbb P_*^v$ for translation of its angle by $v$. Uniformly for real $v$,
\[
 \|\mathbb P_*^v-\mathbb P_*\|_{\rm var}
 \le |v|\,m^{o(1)}+O(m^{-\infty}).
\]
\end{lemma}

\begin{proof}
We give the details of the divergence estimate. Let $A$ and $\chi$ be as in Lemma~\ref{lem:cut}. The cutoff there can be and is taken Lipschitz with an absolute constant in operator norm, since convolution of the operator norm cutoff retains that bound. We will use
\begin{equation}\label{eq:Asample}
 \sum_s\left|\sum_{|j|\le m}z_s^j b_j\right|^2\le 2n\|b\|^2,\qquad
 \sum_s\|(\partial_{\theta_s}A)b\|^2\ll (m^3/n)\|b\|^2
\end{equation}
wherever $\|A-I\|_{\op}\le1/2$. The first bound is the Gram identity. For the second, the $i$th entry before squaring is
$\ii z_s^{-i}\sum_j(j-i)b_jz_s^j/n$. Apply the first bound and sum over $i$. Also $\sum_s|\partial_{\theta_s}\chi|^2\ll m^3/n$. Indeed the differential of the cutoff as a function of $A$ is pairing with a Hermitian matrix of bounded trace norm, by duality with the operator norm. Decompose it into signed rank-one terms and use the second estimate in \eqref{eq:Asample}.

For a symmetric Laurent polynomial $F$ in the eigenvalues whose exponents $u$ satisfy $\sum_s|u_s|\le 2n$, one has
\begin{equation}\label{eq:dirichlet}
 \E\sum_s|\partial_{\theta_s}F|^2\ll n^2\E|F|^2 .
\end{equation}
To see this, multiply by the Vandermonde $\Delta(z)$ with exponents $0,\ldots,n-1$. The negative angular Laplacian has $\Delta$ as eigenfunction with eigenvalue $c_n=\sum_{j=0}^{n-1}j^2$. For real $F$, integration by parts gives
\[
 \int |\Delta|^2|\nabla F|^2
   =\int|\nabla(F\Delta)|^2-c_n\int|F\Delta|^2
\]
with uniform torus measure. Every frequency in $F\Delta$ has squared length at most $c_n+8n^2$. Use Parseval and treat real and imaginary parts separately.

Let $g=g^{(0)}$ and $R=R^{(0)}$. From the proof of Proposition~\ref{pr:inverse} and Lemma~\ref{lem:transfer},
\begin{equation}\label{eq:Rboth}
 \|g\|_U\le m^{o(1)},\qquad
 \|R\|_U\le m^{-1/2+o(1)},\qquad
 \|\Dv R\|_U\le m^{o(1)} .
\end{equation}
Indeed the weighted norm of $g$ is polynomial in $r$ for fixed weight parameters, and the transfer costs $\exp(O((\log r)^2))$. For the residual use \eqref{eq:smallR} and the divergence estimate in Lemma~\ref{lem:stein}. Define $b=\chi A^{-1}(R_i)_{|i|\le m}$, extended by zero. By \eqref{eq:Asample}, \eqref{eq:dirichlet} applied to each $R_i$, and differentiation of the inverse,
\[
 \E\|b\|^2\ll\|R\|_U^2,\qquad
 \E\sum_s\|\partial_{\theta_s}b\|^2\ll n^2\|R\|_U^2.
\]
Here \eqref{eq:dirichlet} applies since $Q+m<n$. Put $Y_s=n^{-1}\sum_{|j|\le m}z_s^jb_j$. The weighted divergence $\operatorname{div}_\rho Y=\rho^{-1}\sum_s\partial_{\theta_s}(\rho Y_s)$ satisfies
\begin{equation}\label{eq:bochner}
 \E|\operatorname{div}_\rho Y|^2
 \le \E\|\nabla Y\|_{\rm HS}^2+
   2\E\sum_{s<t}\frac{|Y_s-Y_t|^2}{|z_s-z_t|^2}.
\end{equation}
For a real field, two integrations by parts give the trace of $(\nabla Y)^2$ and the quadratic form of $-\nabla^2\log\rho$. Differentiating the pair logarithms gives the displayed second term. One can integrate off the diagonals and take limits, since the first divergence extends smoothly by the divided differences, $\rho$ vanishes quadratically, and the second-order poles cancel against $\rho$. Apply the real inequality to both parts of the field.

For derivatives hitting $b$, sampling in \eqref{eq:Asample} bounds the first term of \eqref{eq:bochner} by $O(n\|R\|_U^2)$, and derivatives hitting $z_s^j$ cost $O(m^2\|R\|_U^2/n)$. The squared coefficient norm of the divided difference of $\sum b_jz^j$ is $\sum |j||b_j|^2$, since distinct $j$ give disjoint total exponents. Both variables have exponents in $[-m,m]$. Sampling twice bounds the second term by $O(m\|R\|_U^2)$. Hence $\|\operatorname{div}_\rho Y\|_2\ll\sqrt n\|R\|_U$.

The field $\chi V(g)-Y$ moves the phase at speed $\chi$ and fixes the observed traces by Lemma~\ref{lem:field}. Its divergence has $L^1$ norm at most $m^{o(1)}$. Indeed use \eqref{eq:Rboth}, $\Dv\mathbf e_0=0$, and the estimate just proved. The derivative hitting $\chi$ in $\chi V(g)$ costs $O(m^{-\infty})$ by Cauchy--Schwarz, the exceptional probability in Lemma~\ref{lem:cut}, and $\|V(g)\|_2\ll\|g\|_U$ from the $O(n)$ possible marks. Integrate by parts on smooth tests, integrate the resulting bound along phase translations and restore the exceptional mass. Regularity of the measures proves the lemma.
\end{proof}

\subsection{The enlarged observation}
In real coordinates use $x_{\pm j}=(x_{j,1}\pm\ii x_{j,2})/\sqrt2$ for $j>0$. Thus $x_j$ standard complex corresponds to a standard real pair. Let
\begin{equation}\label{eq:choices}
 \begin{gathered}
 L=\log m,\qquad b_*=\log L,\qquad K=m+\lceil m/L^4\rceil,\\
 a=\tfrac12(\log r-20\log\log r),\qquad A_0=(a+1)/m,\qquad
 c_*=\sqrt{1-m^{-50}} .
 \end{gathered}
\end{equation}
All estimates are for sufficiently large $m$, so $a>1$ and $a\asymp b_*$. Let $\sigma_j=c_*$ for $1\le j\le m$, tapered smoothly to zero at $K$ by a fixed smooth nonincreasing profile of $(j-m)/(K-m)$. Put $\tau_j=(1-\sigma_j^2)^{1/2}$. Diagonal multipliers act on both real components. With $G\sim\gamma_K$ independent, define
\[
 y=\sigma T_K(U)+\tau G,\qquad
 w_A(\phi)=\sum_{d\in\Z}e^{-A_0d^2/2+\ii d\phi}.
\]
Let $\mu$ be the law of $y$ with Haar measure weighted by $w_A(\phi)$. This weight is the density of a wrapped real Gaussian of variance $A_0$ relative to the uniform phase. We write $\E_0$ for the unweighted expectation over $U,G$. We have
\begin{equation}\label{eq:subgauss}
 \E_0 e^{t\cdot y}\le e^{|t|^2/2},\qquad
 |w_A(\phi+\ii u)|\ll A_0^{-1/2}e^{u^2/(2A_0)}
 \quad (t,u,\phi\ \text{real}).
\end{equation}
The first estimate follows from the holomorphic comparison of Lemma~\ref{lem:transfer} as in Lemma~\ref{lem:cut}, and also holds for any list $T_k(U)$ without added noise. The second follows by completing the square in the Fourier series.

\begin{corollary}\label{cor:smooth}
Writing $\pi_m$ for projection onto the first $m$ coordinates,
\[
 \|(\pi_m)_*\mu-\mu_0\|_{\rm var}\le m^{-1/2+o(1)} .
\]
\end{corollary}
\begin{proof}
The conditional trace law at phase $\phi$ is $\mu_\phi$, and $\mu_\phi$ is periodic because $V$ is invariant under multiplication by $n$th roots of unity. After randomizing the phase in the joint law of Lemma~\ref{lem:phase}, rotate back by minus the new angle as in \eqref{eq:tv}. This gives the phase mixture in the corollary before multiplication by $c_*$ and addition of noise. Lemma~\ref{lem:phase} bounds its error by $m^{o(1)}\sqrt{A_0}+O(m^{-\infty})$.

For clarity, the tiny noise also has a variation bound. On the cutoff in Lemma~\ref{lem:cut} any unit real trace direction $v$ with zero phase velocity is obtained using coefficients $\chi A^{-1}b^v$, where $b^v_0=0$ and $b^v_{-j}=v_j/(\ii\sg(j)\sqrt{|j|})$ for $j\ne0$. In \eqref{eq:bochner} the same bounds apply with $\|R\|_U$ replaced by a constant. The field annihilates $w_A$, so the $L^1$ divergence cost after weighting is $O(A_0^{-1/2}\sqrt n)$. For dilations multiply the coordinate fields by the trace coordinates and sum, using the product rule and the bound $O(n)$ on each coordinate. The cost is at most $O(m^5)$ for both types of motion. Integrate these bounds for translations and logarithmic dilations on the fixed cutoff measure, then restore its omitted mass, $O(m^{-\infty})$ by \eqref{eq:subgauss}. The expected translation length is $O(m^{-25}\sqrt m)$ and $|\log c_*|=O(m^{-50})$.
\end{proof}

\section{A restricted inverse transform}\label{sec:gas}

For the remainder of the proof all complexifications of real Euclidean coordinates use bilinear dot products. In the signed coordinates just introduced $v\cdot x=\sum_{0<|j|\le K}v_{-j}x_j$. Set
\[
 \mathcal R(v)=\int e^{v\cdot y-v\cdot v/2}\,\dd\mu(y),\qquad
 \rho_j=\tanh(A_0j),\qquad d_j=1-\rho_j\quad(1\le j\le K).
\]
Here $\rho_j$ are numbers unrelated to the Haar density $\rho$. Let $M=4K+1$, $\vartheta_i=2\pi i/M$ for $0\le i<M$. Define a real linear map $\mathcal V$ from $\mathbb R^M$ to the real coordinate space of $\C^K$ by
\begin{equation}\label{eq:Vloc}
 (\mathcal Vh)_j=\ii\sg(j)\sqrt{\rho_{|j|}/M}
                \sum_{i=0}^{M-1}e^{\ii j\vartheta_i}h_i
 \qquad (0<|j|\le K).
\end{equation}
Grid orthogonality gives $\mathcal V\mathcal V^\top=\operatorname{diag}(\rho_j)$ in real pairs. With $g$ a standard real Gaussian in dimension $2K$ put
\[
 \mathcal Z(x,h)=\E_g\mathcal R(x+\ii\mathcal Vh+\ii\sqrt d\,g).
\]
The $g$ integral is locally uniformly absolutely convergent at fixed $m$ since $\max d_j<1$ and $\mathcal R$ is the normalized transform of a bounded vector with independent Gaussian noise. It is entire in $x,h$.

Fix
\[
 k_0=\lceil L\rceil,\qquad T=b_*^3\sqrt L,\qquad R_*=\sqrt L/b_*^2 .
\]
Use a smooth even cutoff $\chi_0$ between zero and one, equal to one on $[-1,1]$ and zero outside $[-2,2]$, with a bounded first derivative. We specify its higher regularity in Section~\ref{sec:realinv}. Define
\begin{equation}\label{eq:restricted}
 I(x)=\int\mathcal Z(x,h)\prod_{i=0}^{M-1}\chi_0(h_i/T)\,\dd\gamma_M^{\mathbb R}(h),
\end{equation}
where $\gamma_M^{\mathbb R}$ is the standard real Gaussian law. We prove two estimates. The first evaluates $I$ on a set of high Gaussian probability. The second, in Sections~\ref{sec:realinv}--\ref{sec:jac}, compares $I\gamma_K$ with $\mu$ in variation, without a tail bound for the unrestricted exponential approximation.

\subsection{Two circles}
A label $\alpha=(\epsilon,z)$ consists of $\epsilon=\pm1$ and a point on $|z|=e^{-\epsilon a/m}$. Integration in $\alpha$ sums the two normalized angular integrals. Write
\begin{align*}
 \ell_z(v)&=\sum_{j=1}^K\frac{\sigma_j}{\sqrt j}(v_jz^j-v_{-j}z^{-j}),&
 D_j(t)&=1-t\rho_j,\\
 H_t&=\sum_{j=1}^K\sigma_j^2D_j(t)/j,&
 b_t(u)&=\exp\sum_{j=1}^K\sigma_j^2 D_j(t)(u^j+u^{-j})/j .
\end{align*}
For $0\le t\le1$ and $\alpha'=(\epsilon',z')$ define
\begin{align}
 p_t(\alpha)&=(-1)^n z^{\epsilon n}
  \exp\{H_t-A_0/2+\epsilon\ell_z(x+\ii\mathcal Vh)\},\notag\\
 q_t(\alpha,\alpha')&=
 \big[e^{-A_0}C(z/z')b_t(z/z')\big]^{\epsilon\epsilon'} .\label{eq:weightgas}
\end{align}
Here $C(u)=(1-u)(1-u^{-1})$ as in Section~\ref{sec:moment}. Later $t$ will interpolate a Gaussian integral. Only $t=1$ is used in the infinite series.

\begin{lemma}\label{lem:gas}
For all sufficiently large $m$,
\begin{equation}\label{eq:gas}
 \mathcal Z(x,h)=\sum_{s\ge0}\frac1{s!}\int
 \prod_{i=1}^s p_1(\alpha_i)
 \prod_{i<j}q_1(\alpha_i,\alpha_j)\prod_i\dd\alpha_i .
\end{equation}
The series converges absolutely for each $x,h$. For every finite set of labels,
\begin{equation}\label{eq:stability}
 \prod_{i<j}|q_1(\alpha_i,\alpha_j)|\le e^{C_0s},\qquad
 C_0=O(1+\log(1+a)).
\end{equation}
\end{lemma}

\begin{proof}
First do the algebra for each winding number separately. The symbol in the proof of Lemma~\ref{lem:expansion} now has logarithm
$\sum_{0<|j|\le K}\sigma_{|j|}v_{-j}w^j/\sqrt{|j|}$. Its Szeg\H{o} factor cancels the Gaussian normalization in $\mathcal R$ after the added noise is included. Its ratio of negative to positive factors is $\exp\ell_{1/w}(v)$. Use the calculation from \eqref{eq:fred} through \eqref{eq:twoD}, inverting the integration variables. An outer variable $x_i$ there becomes an inner point $z=1/x_i$ of sign $+1$. A $y_j$ becomes an outer point of sign $-1$. Thus the integrand has one factor
$(-1)^n z^{\epsilon n}e^{\epsilon\ell_z(v)}$ per point and pair factors $C(z/z')^{\epsilon\epsilon'}$. For opposite winding replace the symbol by its reflection and invert the variables back, interchanging the counts. The weight on the difference of counts is $e^{-A_0(\sum_i\epsilon_i)^2/2}$. Summing over counts gives the factorials in \eqref{eq:gas}, since choosing signs among $s$ labels accounts for the binomial coefficient.

Substitute $v=x+\ii\mathcal Vh+\ii\sqrt d\,g$. The Gaussian covariance of $\ell_z(\sqrt d\,g),\ell_{z'}(\sqrt d\,g)$ in the bilinear convention is the negative of the defining sum in $\log b_1(z/z')$. Averaging gives the factors $e^{H_1}$ and $b_1^{\epsilon\epsilon'}$. We justify this interchange and \eqref{eq:stability} simultaneously.

\smallskip
\noindent\textit{The quadratic form.}
Write $z=e^{v+\ii\theta}$, $z'=e^{w+\ii\theta'}$ locally, now with real logarithmic radii $v,w$. On $[-A_0,A_0]$ times the circle, the logarithm of the unsigned pair modulus is
\begin{align*}
 K_0(v,w;\theta-\theta')
 &=|v-w|-A_0\\
 &\quad-2\sum_{j\ge1}
 \left(e^{-j|v-w|}-\sigma_j^2 d_j\cosh(j(v-w))\right)
       \frac{\cos(j(\theta-\theta'))}{j},
\end{align*}
with $\sigma_j=0$ for $j>K$. Its quadratic form on smooth real densities is nonpositive. In fact $A_0-|v-w|$ is half the integral of $\sg(v-t)\sg(w-t)$ over $[-A_0,A_0]$. The positive kernel $P_j(v,w)=e^{-j|v-w|}$ satisfies, in positive semidefinite order,
\[
 P_j(v,w)\succeq d_j\cosh(jv)\cosh(jw).
\]
For positivity use its nonnegative Fourier transform on the line. For the inequality apply Cauchy--Schwarz in the kernel to the sum of the two endpoint masses. Its potential is $2e^{-jA_0}\cosh(jv)$ and its energy is $2(1+e^{-2jA_0})$. Thus the coefficient is $2/(1+e^{2jA_0})=d_j$. In particular the Fourier kernels remain positive even if we delete the positive summand $\sigma_j^2d_j\sinh(jv)\sinh(jw)$ from the parentheses after expanding $\cosh(j(v-w))$. The logarithmic singularity is locally integrable, and testing against smooth densities justifies the Fourier expansion by angular decay.

\smallskip
\noindent\textit{Self-interactions and absolute convergence.}
Replace each point by a translate of a fixed smooth radial probability density scaled to radius $1/(2m)$ in the $(v,\theta)$ coordinates, retaining its sign. For like signs this increases or preserves the interaction, since $\log|C|$ is subharmonic separately. For opposite signs the disks are disjoint and the mean value property gives equality. The other terms are harmonic in each coordinate pair. The self-interaction of one smoothed point is
\[
 -2\log m+2H_1-A_0+O(1)\ge -O(1+\log(1+a)).
\]
Indeed the first term follows by scaling the logarithmic singularity, and $H_1\ge\log(m/(1+a))-O(1)$ by summing to $m/(1+a)$ and using $\tanh(A_0j)\le A_0j$. Half the full energy minus half the diagonal sum now gives \eqref{eq:stability}.

Averaging the absolute value of the original Gaussian integrand, instead of taking the absolute value after averaging, adds to the log modulus
\begin{equation}\label{eq:variancepenalty}
 \sum_{j=1}^K\frac{d_j\sigma_j^2}{j}
 \left|\sum_i\epsilon_i\sinh(jv_i)e^{\ii j\theta_i}\right|^2 .
\end{equation}
This is half the variance of the imaginary part of the Gaussian exponent, by the real pair normalization. Each inner sum is unchanged by smoothing. In half the full smoothed energy this addition exactly cancels the negative contribution from the $\sinh$ summands above, including their diagonals. The remaining energy is still nonpositive. Thus the absolute integrals before the Gaussian averaging are bounded by $e^{C_0s}$ times the product of the one-point moduli in \eqref{eq:gas}. These are bounded at fixed $m,x,h$, and the factorial gives summability. This proves the interchange as well as the lemma.
\end{proof}

\begin{remark}\label{rm:wrongend}
The sign of the quadratic form can be tested explicitly. With $v=a/m$, use the same angular Fourier mode $j$ at the two radii $\pm v$, with equal real coefficients. The radial matrix $P_j-\alpha\cosh(j(\cdot-\cdot))$ on this vector gives
\[
 2+2e^{-2jv}-4\alpha\cosh^2(jv).
\]
This is negative for $\alpha>2/(1+e^{2jv})$. The test also works with smooth densities by approximation. At $t=0$ and $j=m$, the coefficient $\alpha=\sigma_m^2$ violates this bound for large $m$. Thus the quadratic-form argument for absolute convergence cannot simply be carried to $t=0$. We interpolate only the first two connected integrals.
\end{remark}

\subsection{Bounds uniform in the integration variables}
The following estimates hold for $0\le t\le1$. Subpower factors $m^{o(1)}$ in them are deterministic and uniform on the specified sets. Write $\theta(z,w)$ for cyclic angular distance. With $L_i(z)=\ii\ell_z(\mathcal V\mathbf e_i)$, the choice of signs in \eqref{eq:Vloc} gives
\[
 L_i(z)=-\frac1{\sqrt M}\sum_{0<|j|\le K}
  \sigma_{|j|}\sqrt{\rho_{|j|}/|j|}\,z^j e^{\ii j\vartheta_i}.
\]
We claim
\begin{equation}\label{eq:localsum}
 \sup_z\sum_i|L_i(z)|\ll (1+a)^2e^a b_*,
 \qquad \sup_i\int|L_i(z)|\,\dd\alpha\le m^{-1+o(1)}.
\end{equation}
Temporarily include the zero frequency by continuity. Apart from $1/\sqrt{mM}$, the multiplier samples
$f(v)=(\tanh((1+a)v)/v)^{1/2}$ times the taper and $e^{-\epsilon av}$ at $v=j/m$. The extension of $f$ is even, decreasing on the positive axis, and its first two derivatives are $O((1+a)^{3/2})$ and $O((1+a)^{5/2})$ by rescaling. The product has supremum and variation $O(\sqrt{1+a}\,e^a)$ and integral of the absolute second derivative $O((1+a)^3 e^a L^4)$ by the taper width. At distance $s$ from $-\vartheta_i$, summation by parts zero, one, or two times gives a bound
\[
 C\sqrt{1+a}\,e^a
 \min\{1,(ms)^{-1},(1+a)^3 L^4(ms)^{-2}\}.
\]
Summing or integrating this estimate gives \eqref{eq:localsum} since $\log((1+a)^3 L^4)=O(b_*)$. The removed zero frequency costs $O(\sqrt{1+a}/m)$ per entry.

For $x$ distributed as $\gamma_K$, $\Re\ell_z(x)$ has variance at most
$2\sum_{j\le K}\sinh^2(aj/m)/j=O((1+a)^2 e^{2a})$. A grid of $O(K)$ points, Bernstein's inequality and Gaussian tails give, outside probability $O(m^{-10})$,
\begin{equation}\label{eq:goodX}
 \sup_z|\Re\ell_z(x)|\le C(1+a)e^a\sqrt L .
\end{equation}
Use this set of $x$ through the contour deformation below. Since $e^a=\sqrt r/(\log r)^{10}$ and $r\sim L/b_*$, both the bound in \eqref{eq:goodX} and $4T$ times the first bound in \eqref{eq:localsum} are $o(L)$. Moreover $ar=(1/2+o(1))L$. Thus uniformly for complex $\|h\|_\infty\le4T$,
\begin{equation}\label{eq:actbd}
 \sup_\alpha |p_t(\alpha)|\le m^{1/2+o(1)} .
\end{equation}

For $s=\theta(z,z')$ we have
\begin{equation}\label{eq:pairbd}
 |q_t(\alpha,\alpha')-1|\le m^{o(1)}\min(1,(ms)^{-1}),\qquad
 \sup_\alpha\int|q_t(\alpha,\alpha')-1|\,\dd\alpha'\le m^{-1+o(1)}.
\end{equation}
Here and below the minimum at $s=0$ is one. For $s\ge1/m$, start with the sharp sum through $m$ and use the proof of Lemma~\ref{lem:circles} with radial change at most $2a/m$. A logarithm of $C(z/z')b(z/z')$ has size $O(e^{2a}/(ms))$. To replace $b$ by $b_t$ note that
$(\sigma_j^2D_j(t)-\mathbf1_{j\le m})/j$ has supremum and total variation $O((1+a)/m)$ on the positive integers. This uses monotonicity of $\tanh(A_0j)/j$ and the taper. Multiplying by the radial powers costs $O(e^{2a})$ and summing by parts gives $O((1+a)e^{2a}/(ms))$. This also absorbs $A_0$. Since $(1+a)e^{2a}=o(L)$, exponentiation gives the claimed bound. For $s<1/m$ the defining sum for $\log b_t$ is $2\log m+O(1+(1+a)e^{2a})$, by comparison termwise with $2/j$ through $m$. Like signs have $|C|\ll m^{-2}$, and opposite signs have $|C|\gg m^{-2}$ by radial separation. Integration proves the second bound.

\subsection{Reduction to one and two points}
Set
\begin{align*}
 S_t(h)&=\int p_t(\alpha)\,\dd\alpha,\\
 U_t(h)&=\tfrac12\iint p_t(\alpha)p_t(\alpha')
               (q_t(\alpha,\alpha')-1)\,\dd\alpha\,\dd\alpha',
 & P_t(h)&=S_t(h)+U_t(h).
\end{align*}
Here $P_t$ denotes this function only, independently of the semigroup in Section~\ref{sec:tv}. Uniformly on the box above we have
\begin{equation}\label{eq:connected}
 \mathcal Z(x,h)=\exp\{P_1(h)+O(m^{-1/2+o(1)})\}.
\end{equation}
Indeed expand each interaction at $t=1$ as $1+f_{ij}$ with $f_{ij}=q_{ij}-1$. Grouping graphs by connected components gives the exponential of the connected terms as a formal series in a common scalar multiplying the activities. The sum of products of $f$ over connected graphs on $s$ vertices is bounded in modulus by
\[
 e^{C_0s}\sum_{\mathcal T}\prod_{ij\in\mathcal T}|f_{ij}|
\]
over spanning trees $\mathcal T$. For completeness order edges by decreasing $|q|$ with ties broken deterministically. Group graphs according to the tree selected by Kruskal's algorithm with this order. Optional edges are exactly those later than every tree edge on their path, by the cycle criterion. Summing over these edges introduces the product of their $q$ factors. Inside each component of the tree edges with $|q|>1$, every omitted pair has modulus at least one, whether it is a tree edge or is earlier than some edge on its path. Use \eqref{eq:stability} on each such component. Optional edges between components have modulus at most one. This proves the bound including the case of zero factors.

Integrating leaves using \eqref{eq:pairbd}, the term of order $s\ge2$ costs at most
\[
 \frac{2s^{s-2}}{s!}e^{C_0s}
 (m^{1/2+o(1)})^s(m^{-1+o(1)})^{s-1}.
\]
The subpower bounds per vertex are uniform in $s$. The series converges even for scalar of modulus two, so the formal identity holds at one. Summing $s\ge3$ proves \eqref{eq:connected}.

\section{Evaluation by complex transport}\label{sec:transport}

The exponential in \eqref{eq:connected} can have large modulus. We keep its relative error under control by a change of contour. Write $\nabla,\Delta$ for holomorphic derivatives in $h$ and the sum of their squares. Uniformly on the box,
\begin{align}
 \max_i\left(|\partial_i S_t|+\sum_j|\partial_i\partial_j S_t|\right)
        &\le m^{-1/2+o(1)},\notag\\
 \max_i\left(|\partial_i U_t|+\sum_j|\partial_i\partial_j U_t|\right)
        &\le m^{-1+o(1)}.\label{eq:deract}
\end{align}
Each derivative introduces a sum of at most two $\epsilon L_i$ factors. The fixed derivative gains $m^{-1+o(1)}$ in the integrated bound by \eqref{eq:localsum}. In a pair integrate the other point first using \eqref{eq:pairbd}. A summed derivative costs at most $m^{o(1)}$.

\subsection{The transport equation}
Both $p_t(\alpha)$ and $p_t(\alpha)p_t(\alpha')q_t(\alpha,\alpha')$ solve $(\partial_t+\tfrac12\Delta)f=0$ directly from \eqref{eq:weightgas} and $\mathcal V\mathcal V^\top=\operatorname{diag}(\rho_j)$. In particular
\[
 (\partial_t+\tfrac12\Delta)P_t=-\tfrac12\nabla S_t\cdot\nabla S_t,\qquad
 (\partial_t+\tfrac12\Delta)e^{P_t}=e^{P_t}O(m^{-1/2+o(1)}).
\]
The first identity subtracts $S_t^2/2$ in the connected pair. For the second use $\|\nabla S_t\|_2\le m^{o(1)}$ and $\|\nabla U_t\|_2\le m^{-1/2+o(1)}$. For $0\le u\le1$ define
\[
 \omega_u(v)=(2\pi)^{-M/2}e^{-v\cdot v/2+P_{u^2}(uv)},\qquad
 W_u(v)=(\nabla P_{u^2})(uv).
\]
The gradient acts before substitution. The chain rule gives
\begin{equation}\label{eq:trans}
 \partial_u\omega_u+\operatorname{div}_v(\omega_u W_u)
     =O(m^{-1/2+o(1)})\omega_u .
\end{equation}

\subsection{Deforming the box}
Let $\psi$ be a smooth real function between zero and one, equal to one on $[-1/2,1/2]$ and zero outside $[-3/4,3/4]$. Starting from $v(0)=y'\in[-2T,2T]^M$ solve
\[
 v_i'(u)=\psi(\Re v_i(u)/T)W_{u,i}(v(u)).
\]
Write $\delta_m=m^{-1/2+o(1)}$, allowing different uniform subpower factors. By \eqref{eq:deract} every coordinate moves by at most $\delta_m$, so the flow exists on the whole interval. Its complex matrix $J=\partial_{y'}v$ of derivatives in the real initial coordinates satisfies $\|J-I\|_{\infty\to\infty}\le\delta_m$. In fact the maximum absolute row sum of $J'$ is bounded by $\delta_m$ times that of $J$ by differentiation, including the real cutoff derivative. Hence $J^{-1}$ has bounded maximum absolute row sum.

Let $N_b(y')$ count indices with $|y'_i|\ge T/3$. The error $e=v'-W_u(v)$ has at most these rows active, with component and derivative row sums bounded by $\delta_m$. Jacobi's formula and \eqref{eq:trans} give
\begin{align*}
 \frac{\partial_u(\omega_u(v)\det J)}{\omega_u(v)\det J}
 &=O(\delta_m)+e\cdot\nabla_v\log\omega_u+
                   \tr((\partial_{y'}e)J^{-1})\\
 &=O((1+N_b(y'))\delta_m),
\end{align*}
using $\|\nabla_v\log\omega_u\|_\infty\le 3T+\delta_m$ and absorbing $T$ into the subpower factor.

Apply Stokes' theorem on the parameter cylinder to the pullback of
\[
 (2\pi)^{-M/2}\mathcal Z(x,v)e^{-v\cdot v/2}
 \prod_i\chi_0(\Re v_i/T)\,\dd v_0\wedge\cdots\wedge\dd v_{M-1}.
\]
The holomorphic part is closed. Wherever a cutoff derivative is nonzero the corresponding coordinate stayed real and stationary from the start, by the velocity cutoff and the displacement bound. Thus $\dd\Re v_i\wedge\dd v_i$ pulls back to zero there. The side integrals vanish, and the cutoff product is unchanged. At time one \eqref{eq:connected} applies. The transported integrand with its Jacobian is therefore $\omega_0(y')$ times the cutoff product and an exponential with exponent bounded by $(1+N_b(y'))\delta_m$. Under $\gamma_M^{\mathbb R}$ the count $N_b$ is binomial with mean $O(m^{-\infty})$. Its exponential moment at $\delta_m$ is $1+O(m^{-\infty})$. Using $|e^z-1|\le e^{|z|}-1$ gives, uniformly under \eqref{eq:goodX},
\begin{equation}\label{eq:clipeval}
 I(x)=e^{P_0(0)}(1+O(m^{-1/2+o(1)})).
\end{equation}

\subsection{The initial value}
Put
\begin{equation}\label{eq:tapered}
 X_\sigma(x)=(-1)^n e^{H_{t=0}}[z^n]e^{-\ell_z(x)},\qquad
 B_\sigma=[z^n]b_0(z).
\end{equation}
Here $b_0$ means the tapered function at $t=0$. We have $B_\sigma\sim B$ by positivity, comparison from above with $B(n,K)$ using Lemma~\ref{lem:tuning}, and comparison from below with the sharp sum through $m$ multiplied in the exponent by $1-m^{-50}$. The latter change in coefficient is at most $2m^{-50}He^{2H}$, by evaluating the difference at one. Recall $B^{\pm1}=m^{o(1)}$.

Returning each single contour to the unit circle gives
$S_0(0)=2e^{-A_0/2}\Re X_\sigma(x)$. For $x\sim\gamma_K$, at $h=0$ the expectation of $p_0(\alpha)p_0(\alpha')$ is
\[
 e^{-A_0}z^{\epsilon n}(z')^{\epsilon'n}b_0(z/z')^{-\epsilon\epsilon'} .
\]
Equal signs integrate to zero by simultaneous rotation. For opposite signs, write $u=z/z'$ with $|u|<1$. Multiplying by $q_0-1$ gives
\[
 u^n(C(u)^{-1}-e^{-A_0}b_0(u)).
\]
The first term has zero integral because $C(u)^{-1}=-\sum_{j\ge1}ju^j$. Hence
\begin{equation}\label{eq:Umean}
 \E U_0(0)=-e^{-A_0}B_\sigma,\qquad
 \E|U_0(0)-\E U_0(0)|^2\le m^{-1/3+o(1)} .
\end{equation}

Here are details for the variance. For ratios on the two circles the estimates \eqref{eq:bds} and \eqref{eq:replace} hold for $b_0$ and $1/b_0$ in place of $b,c$. Indeed the proof of \eqref{eq:pairbd} bounds a logarithm of $Cb_0$ for $s\ge1/m$ and estimates $\log b_0$ directly below this distance. For the squared modulus of a pair integral with signs fixed, conjugating its copy reverses the signs and sends each point to its reciprocal conjugate. There are then two positive and two negative points. Gaussian expectation of the four activities gives their monomial powers times $e^{-2A_0}$ and the six factors $b_0(z_i/z_j)^{-\epsilon_i\epsilon_j}$. Since $e^{-4ar}=m^{-2+o(1)}$, their product with the powers is bounded as in \eqref{eq:dom} by
\[
 m^{-2+o(1)}\sum_{\pi\in S_2}
 \prod_{i=1}^2(m^{-1}+\theta(s_i,t_{\pi(i)}))^{-2},
\]
with $s_i,t_i$ positive and negative points respectively. Use distinct auxiliary radial shifts of order $1/m$ for this bound. Both factors $q_0-1$ cost $m^{o(1)}$. As in Section~\ref{sec:pairings}, outside the matching regions the integrated cost is $O(m^{-1/3+o(1)})$. If the two points in an original pair are separated by at least $m^{-1/3}$, \eqref{eq:pairbd} gains $m^{-2/3+o(1)}$. This always happens for like signs on these regions. For opposite signs only the matching internal to each original pair remains. Its four cross factors have product $1+O(m^{-1/3+o(1)})$ by \eqref{eq:replace} for $b_0$ and the displacement bound from Section~\ref{sec:pairings}. Deleting them and extending the isolated integrals to the full contours costs $O(m^{-1/3+o(1)})$. The result is the squared modulus of the mean of that pair integral. This proves \eqref{eq:Umean} by summing the four centered terms in $L^2$.

Combining \eqref{eq:clipeval}--\eqref{eq:Umean} with $\E|X_\sigma|^2=B_\sigma$ gives an absolute $c>0$ such that outside a set of $\gamma_K$ probability $O(m^{-c})$,
\begin{equation}\label{eq:Iasymp}
 I(x)=\exp\{2\Re X_\sigma(x)-B_\sigma\}(1+O(m^{-c})).
\end{equation}
For instance, use deviations $m^{-1/20}$ for $U_0(0)$ and discard $|X_\sigma|>m^{1/4}$. This is a relative estimate on the indicated set. No conclusion about the complement has yet been drawn.

\section{Removing the Fourier cutoff}\label{sec:realinv}

We next prove
\begin{equation}\label{eq:remove}
 \|\mu-I\gamma_K\|_{\rm var}=O(m^{-\infty}).
\end{equation}
The number of cutoff factors in \eqref{eq:restricted} grows linearly in $m$. We use a partition of the angular configurations and estimates for mixed derivatives at arbitrary subsets of sites. A bound for derivatives at one site alone would leave a factor exponential in the dimension.

\subsection{An identity on the real domain}
Choose $\chi_0$ by convolving a fixed even smooth cutoff, one on $[-5/4,5/4]$ and zero outside $[-7/4,7/4]$, with $k_0$ uniform probabilities on $[-1/(4k_0),1/(4k_0)]$. Write $\chi_0(h/T)=\int e^{-\ii vh}\psi_T(v)\,\dd v$ and $\delta_*=\delta_0-\psi_T(v)\dd v$. Then
\begin{equation}\label{eq:psi}
 \|\psi_T\|_1\le C,\qquad
 \int |v|^{k_0}|\psi_T(v)|\,\dd v\le C(Ck_0/T)^{k_0},\qquad
 \int v^j\,\dd\delta_*=0\quad(0\le j<k_0).
\end{equation}
Indeed each sinc factor is bounded by $\min(1,4k_0/|Tv|)$ and the cancellations follow from flatness at zero.

For a smooth compactly supported test $f$ with $|f|\le1$ put
\begin{equation}\label{eq:Jf}
 J_f(v)=\int f(y-\mathcal Vv)
  \exp\left(y\cdot\mathcal Vv-\frac{|\mathcal Vv|^2+|v|^2}{2}\right)\dd\mu(y)
 \quad(v\in\mathbb R^M).
\end{equation}
Then
\begin{equation}\label{eq:physical}
 \int fI\,\dd\gamma_K=\int J_f(v)\prod_{i=0}^{M-1}\psi_T(v_i)\,\dd v_i .
\end{equation}
In fact, before applying the cutoff, $p=\mathcal Vh+\sqrt d\,g$ is standard real Gaussian, and $h$ conditional on $p$ has mean $\mathcal V^\top p$ and covariance $I-\mathcal V^\top\mathcal V$. Inserting the Fourier representations gives the factor $e^{-\ii p\cdot\mathcal Vv-(|v|^2-|\mathcal Vv|^2)/2}$. The $p$ Gaussian cancels the factor $e^{|p|^2/2}$ in $\mathcal R$. In real dimension $2K$ the Fourier kernel is $(2\pi)^{-2K}\exp(\ii p\cdot(y-x-\mathcal Vv))$, multiplying $f(x)e^{x\cdot y-|x|^2}$. Fourier inversion sets $x=y-\mathcal Vv$ and gives \eqref{eq:Jf}. For rigor first restrict $p$ to a ball, then let its radius tend to infinity. On the original side the cutoffs bound $h$ and $\max d_j<1$. On the Fourier side integrate $x$ first. Its transform decreases faster than any power of $|p|$ with constants bounded by a polynomial in $|y|$ times $C_f e^{C_f|y|}$ for each fixed dimension. These bounds are integrable. By \eqref{eq:subgauss}, $|J_f(v)|\ll A_0^{-1/2}e^{-|v|^2/2}$, so the right side defines a finite measure at fixed $m$.

\subsection{The mixed derivative bound}
Let $J_*=100K+1$ and $x_j^*=2\pi j/J_*$ for $0\le j<J_*$. Use the distance
$d_*(x,z)=m\,\operatorname{dist}_{\T}(x,z)$ for real angles, and put
$D_*=b_* L^{3/2}$. Distances to an empty set are infinite. Both the auxiliary sites $x_j^*$ and the input sites $\vartheta_i$ have bounded numbers per unit of scaled distance.

\begin{prop}\label{pr:mixed}
There are smooth nonnegative weights $\Psi_E$ on the angular torus forming a partition of unity, indexed by subsets $E$ of the auxiliary sites. Let $J_{f,E}$ denote \eqref{eq:Jf} with $\Psi_E$ inserted, i.e.
\[
 \E_0\left[\Psi_E(\theta)w_A(\phi)\,f(y-\mathcal Vv)
  \exp\left(y\cdot\mathcal Vv-\tfrac12(|\mathcal Vv|^2+|v|^2)\right)\right].
\]
Let $S$ be any subset of input sites at distance at least $D_*$ from $E$, and $s=|S|$. For every real $v$,
\begin{equation}\label{eq:mixed}
 \left|\left(\prod_{i\in S}\frac{\partial_{v_i}^{k_0}}{k_0!}\right)J_{f,E}(v)\right|
 \le m^C\exp(Cs k_0-cr^2|E|)\,R_*^{-k_0s}.
\end{equation}
More generally set
\[
 k_1=\lfloor L^4\rfloor,\qquad R_1=\sqrt L/b_*^{3/2}.
\]
For $\alpha$ supported on $S$, with $0\le\alpha_i\le k_1$ independently and $\alpha!=\prod_i\alpha_i!$, one has
\begin{equation}\label{eq:mixedstrong}
 \frac{|\partial_v^\alpha J_{f,E}(v)|}{\alpha!}
 \le C A_0^{-1/2}
 \exp\left(CsL-cr^2|E|-\tfrac14|v|^2\right)R_1^{-|\alpha|}.
\end{equation}
The constants are independent of $E,S,\alpha,v,m$ and the test $f$ above. Both assertions include $S=\varnothing$. The second implies the first since $R_1\ge R_*$ and $L\le k_0\le k_1$ for large $m$.
\end{prop}

\begin{proof}[Proof of \eqref{eq:remove} given Proposition~\ref{pr:mixed}]
Expand each measure on the right of \eqref{eq:physical} as $\delta_0-\delta_*$. The term choosing only $\delta_0$ is $\int f\,\dd\mu$. For a nonempty set of sites choosing $\delta_*$ insert the partition. At fixed $E$ take $S$ to be the chosen sites at distance at least $D_*$ from $E$. Use the Taylor remainder of order $k_0$ in each of these variables at zero. The lower terms vanish by \eqref{eq:psi}. At fixed dimension every derivative of $J_{f,E}$ is bounded by a polynomial in $|v|$ times a decaying Gaussian, by differentiation in \eqref{eq:Jf}, the trace bound and the Gaussian noise. Thus iterated Taylor integration is valid. The integral remainders use exactly the normalized derivatives in \eqref{eq:mixed}, with probability weight $k_0(1-t)^{k_0-1}\dd t$ on each segment. Thus each far site gives a factor at most
\[
 C e^{Ck_0}(Ck_0/(TR_*))^{k_0}=O(m^{-\infty})
\]
since $TR_*/k_0\sim b_*$. Denote this upper bound per far site by $\eta$. At the other sites use $1+C$ for the variation of $\delta_*$. There are at most $C D_*|E|$ such sites and all their choices cost $\exp(O(D_*|E|))$. With $u=\exp(C D_*-cr^2)$ the total error is bounded by
\[
 m^C\left((1+\eta)^M-1+
 (1+\eta)^M\big((1+u)^{J_*}-1\big)\right).
\]
The first term has $E=\varnothing$ so at least one site is chosen. The second includes $S=\varnothing$. Both $M\eta$ and $J_*u$ are $O(m^{-\infty})$ since $D_*+\log m=o(r^2)$. This proves \eqref{eq:remove} by regularity.
\end{proof}

\section{Localized translations of the traces}\label{sec:local}

We construct the weights and a change of angular variables for Proposition~\ref{pr:mixed}. All estimates below are uniform in the two subsets. To avoid losses depending on the number of translation variables, we keep track of their spatial locations in a power series norm.

\subsection{Kernels on the circle}
Fix $\beta_0=4/5$. Take smooth even cutoffs $P,D_c$ between zero and one, with $P=1$ on $[-1,1]$ supported in $[-2,2]$ and $D_c=1$ on $[-4,4]$ supported in $[-6,6]$, satisfying
\[
 \|P^{(q)}\|_\infty+\|D_c^{(q)}\|_\infty\le C^{q+1}(q!)^{1/\beta_0}.
\]
Such cutoffs of any order $1/\beta_0>1$ are obtained by convolving an interval indicator with uniform probabilities of widths $c j^{-1/\beta_0}$, $j\ge1$, with small total width. Differentiate one of the first $q$ factors for each derivative to get the bound. Define
\[
 D_K(z)=\sum_{j\in\Z} D_c(j/K)e^{-\ii jz},\qquad
 P_K(z)=\sum_{j\in\Z} P(j/K)e^{-\ii jz}.
\]
Let $D_K^+$ and $D_K^-$ be the parts with $j>0$ and $j<0$. For $|\Im z|\le2/m$ and $d_0=d_*(\Re z,0)$ one has
\begin{align}
 |D_K(z)|+|P_K(z)|+m^{-1}|D_K'(z)|
    &\le Cm e^{-c d_0^{\beta_0}},\notag\\
 |(D_K^\pm)'(z)|&\le Cm^2(1+d_0)^{-2} .\label{eq:kernels}
\end{align}
Indeed absorb the imaginary exponential into the multiplier and sum by parts $q$ times for a bound $Cm(C/d_0)^q(q!)^{1/\beta_0}$ in the first line. Write each finite difference as an iterated integral of the derivative on the mesh. Take $q$ a small constant times $d_0^{\beta_0}$ rounded down. For the second line the differentiated one-sided multiplier vanishes at zero and its absolute second differences sum to $O(1)$, giving the claim in two summations.

For each input site $\vartheta_i$ define the velocity profile
\begin{equation}\label{eq:ci}
 c_i(z)=\sum_{j\in\Z}P(j/K)
       \sqrt{\frac{\tanh(A_0j)}{jM}}e^{-\ii j(z-\vartheta_i)}
\end{equation}
with value $\sqrt{A_0/M}$ for the zero coefficient. The ratio inside the root is even. In the same strip,
\begin{equation}\label{eq:ciprofile}
 |c_i(z)|\le C\sqrt{b_*}
       \exp\{-c(d_*(\Re z,\vartheta_i)/b_*)^{\beta_0}\}.
\end{equation}
The positive square root of $\tanh(A_0 Kt)/t$ extends analytically to a complex neighborhood of width $c/b_*$ around $[-2,2]$, with bound $C\sqrt{b_*}$. Indeed the ratio has a removable value at zero and no poles or zeros there by the zeros and poles of $\tanh$. Rescale by $A_0 K$ for the bound. Use Cauchy's estimates and the product rule in the same summation by parts, now with cost $C b_*$ per derivative and overall prefactor $1/\sqrt{KM}$.

Put
\[
 H_{xy}=\exp\{-c_1(d_*(x,y)/b_*)^{\beta_0}\}
\]
for $c_1$ small. Sums over either grid with one argument fixed are $O(b_*)$. By concavity $H_{xy}\ge H_{xz}H_{zy}$. Kernels $Ce^{-c d_*(x,y)^{\beta_0}}$ have uniformly bounded row sums even after division by $H_{xy}^2$.

\subsection{The partition}
For initial angles $\theta_s$ write
\begin{equation}\label{eq:samples}
 A_j^*=\frac1n\sum_s D_K(x_j^*-\theta_s)-1,\qquad
 P_j^\pm=\frac1m\sum_s D_K^\pm(x_j^*-\theta_s).
\end{equation}
Under the unweighted Haar law, the real vector consisting of $r A_j^*,\Re P_j^+,\Im P_j^+$ at all sites is subgaussian in the sense
\begin{equation}\label{eq:gridgauss}
 \E_0 e^{t\cdot Z_*}\le e^{C|t|^2}\quad\text{for real }t.
\end{equation}
The linear map from the normalized traces through $6K$ has norm $O(\sqrt{KJ_*}/m)=O(1)$ by grid orthogonality. Use \eqref{eq:subgauss}. In particular the event $|A_j^*|\ge c_0$ throughout $E$ has probability at most $2^{|E|}e^{-cr^2|E|}$ for fixed $c_0>0$, by summing over signs and applying the Chernoff bound to the signed sum.

Choose $c_0$ sufficiently small below. By the construction above take $0\le\varphi\le1$, equal to one on $[-c_0,c_0]$ and zero outside $[-2c_0,2c_0]$, with derivatives bounded by $C^{q+1}(q!)^{1+1/10}$. Put
\[
 \Psi_E=\prod_{j\notin E}\varphi(A_j^*)\prod_{j\in E}(1-\varphi(A_j^*)).
\]
These functions sum to one. On their respective supports, $|A_j^*|\le2c_0$ off $E$ and $|A_j^*|\ge c_0$ on $E$.

Every arc of scaled length one at distance at least $D_*/4$ from $E$ then contains $O(r)$ eigenangles. Indeed for its midpoint $z$, take
\[
 B_z(x)=K^{-2}\left|\sum_{j\in\Z}P(4j/K)e^{\ii j(x-z)}\right|^2.
\]
On this arc the real part of the sum is bounded below by $cK$ since the frequencies are at most $K/2$. The polynomial has mean $O(1/m)$ and decays as $Ce^{-c d_*(x,z)^{\beta_0}}$. Exact grid reproduction gives
\[
 \frac1n\sum_s B_z(\theta_s)=\frac1{J_*}\sum_j B_z(x_j^*)(1+A_j^*).
\]
Indeed $D_c=1$ on all required frequencies and there is no aliasing. The right side off $E$ is $O(1/m)$, and on $E$ it is $O(m^{-\infty})$ by distance and the trivial $|A_j^*|\le Cm$. This proves the count.

\subsection{The field}
For translation parameters $w_i$ supported on $S$ solve for a trigonometric polynomial $g$ of degree at most $2K$ by
\begin{equation}\label{eq:fieldflow}
 g(z)=\sum_{i\in S}w_i c_i(z)
   -\frac1{J_*}\sum_{j\notin E}P_K(z-x_j^*) A_j^* g(x_j^*).
\end{equation}
The samples $A_j^*$ use the current angles. This is a Neumann series on the grid whenever $|A_j^*|\le3c_0$ off $E$. Choose $c_0$ so the absolute row sums of the kernel divided by $J_*$, weighted by $H^{-2}$ and multiplied by $3c_0$, are below $1/4$. Impose the same bound with weight $\exp(c_2 d_*^{\beta_0})$ for a sufficiently small fixed $c_2>0$, by \eqref{eq:kernels}.

Let $\Phi_w$ be the time-one flow of $\dot\theta_s=g(\theta_s)/n$. It is real for real $w$. In the convention $g(z)=\sum g_a e^{-\ii az}$, for $|j|\le K$,
\begin{equation}\label{eq:gridmove}
 \frac1n\sum_s e^{\ii j\theta_s}g(\theta_s)
 =\sum_{i\in S}w_i[c_i]_j+
  \frac1{J_*}\sum_{h\in E}e^{\ii jx_h^*} A_h^*g(x_h^*).
\end{equation}
Reproduce the left side by summing $e^{\ii jx_h^*}g(x_h^*)(1+A_h^*)$ over the full grid with weight $1/J_*$. The frequency differences are at most $3K$. The constant part gives $g_j$ and \eqref{eq:fieldflow} cancels the terms off $E$, since $P(j/K)=1$. The next estimates make the remaining sum negligible.

\subsection{Analytic control of the flow}
We give bounds on a polydisk large enough to differentiate the smooth partition. For a power series $f=\sum_\nu f_\nu w^\nu$, define
\[
 \|f\|_{R,x}=\sum_\nu |f_\nu|R^{|\nu|}
 \max\big(\{1\}\cup\{H_{x\vartheta_i}^{-1}:\nu_i>0\}\big).
\]
This norm is submultiplicative, and changing the center from $x$ to $y$ costs at most $1/H_{xy}$. In particular, for every positive integer $q$,
\begin{equation}\label{eq:onecost}
 \|f^q\|_{R,x}\le H_{xy}^{-1}\|f^q\|_{R,y}
 \le H_{xy}^{-1}\|f\|_{R,y}^q .
\end{equation}
The first inequality follows coefficient by coefficient from $H_{x\vartheta_i}\ge H_{xy}H_{y\vartheta_i}$. We will use it on the whole product, so the cost of changing center occurs only once. All these inequalities hold for Taylor polynomials with terms above a specified total degree discarded. Let $\|f\|_R$ denote the same sum without the weight. Set $R_0=c_3r/b_*^2$ with $c_3$ a small fixed constant. Then $R_1/R_0=O(b_*^{3/2}/\sqrt L)$.

\begin{lemma}\label{lem:flow}
Starting in the support of $\Psi_E$, write $\theta_s(t)$ for the angular flow, with initial angles $\theta_s^0$. For $0\le t\le1$,
\begin{align}
 \|A_j^*(t)-A_j^*(0)\|_{R_0,x_j^*}&\le c_0,\qquad
 m\|\theta_s(t)-\theta_s^0\|_{R_0,\theta_s^0}\le 1/4 .\label{eq:boot}
\end{align}
For $R\le R_0$, $|\Im z|\le 1/m$, $x=\Re z$, the moving field has
\begin{equation}\label{eq:FS}
 \|g(z)\|_{R,x}\le C R\sqrt{b_*}\sum_{i\in S}H_{x\vartheta_i}=:F_R(x).
\end{equation}
The same bound up to an absolute factor holds at $z=\theta_s(t)$ with center $x=\theta_s^0$. The flow is analytic for $|w_i|<R_0$.
\end{lemma}
\begin{proof}
Work first modulo terms of total degree greater than $N$, with $N$ arbitrary. The coefficients solve triangular integral equations, since the field is linear in its sources $w_i$ at fixed angles. In degree $h$ the right hand side needs the angle series only through degree $h-1$. The matrices at degree zero are invertible. Thus the equations define continuous coefficients up to time one, consistent as $N$ increases.

Assume \eqref{eq:boot} up to a given time. Write $g=\sum_{i\in S}g^{[i]}$ by using sources $w_i c_i$ separately with the \emph{same} current samples, including their full dependence on $w$. On the auxiliary grid define
\[
 U_i=\max_x H_{x\vartheta_i}^{-1}\|g^{[i]}(x)\|_{R,x}.
\]
The source costs $O(R\sqrt{b_*})$ by \eqref{eq:ciprofile}, with $c_1$ small enough for two powers of $H$. At a grid site $y=x_j^*$ off $E$, $\|A_j^*\|_{R,y}\le3c_0$. Recenter the product $A_j^*g^{[i]}(y)$ at $x$ and use $H_{y\vartheta_i}/H_{x\vartheta_i}\le H_{xy}^{-1}$. Then
\[
 U_i\le C R\sqrt{b_*}+
 3c_0 U_i\max_x\sum_y\frac{|P_K(x-y)|}{J_*H_{xy}^2}
 \le C R\sqrt{b_*}+\tfrac14 U_i.
\]
Substitution in \eqref{eq:fieldflow} gives the same envelope up to a constant throughout the strip, by \eqref{eq:kernels}. Summing over $i$ proves \eqref{eq:FS}. For a moving point put $h_u=\theta_u(t)-\theta_u^0$. Cauchy's formula on the circle of radius $1/m$ about $\theta_u^0$ bounds the norm of the $q$th Taylor coefficient in the spatial argument by $C m^q F_R(\theta_u^0)$ with center $\theta_u^0$. Both recentering and comparing envelopes over one scaled unit cost absolute constants. The series after evaluation thus has ratio bounded by $m\|h_u\|_{R,\theta_u^0}\le1/4$ in the geometric majorant.

Integrating the velocity proves the displacement estimate with a strict improvement, since $\sup F_{R_0}/r\ll R_0 b_*^{3/2}/r\ll c_3$. For angles initially within $D_*/3$ of $E$, the weighted displacement is $O(m^{-\infty})$ since
\[
 e^{-c(D_*/b_*)^{\beta_0}}=e^{-c L^{6/5}}=O(m^{-\infty}).
\]
For the change of a sample at $x=x_j^*$, Cauchy's formula and \eqref{eq:kernels} bound the $q$th spatial coefficient of $D_K$ at $x-\theta_u^0$ by $C m^{q+1}e^{-c d_*(x,\theta_u^0)^{\beta_0}}$. Hence by \eqref{eq:onecost},
\begin{align*}
 \|A_j^*(t)-A_j^*(0)\|_{R_0,x}
 &\le \frac Cr\sum_u
 \frac{e^{-c d_*(x,\theta_u^0)^{\beta_0}}}{H_{x\theta_u^0}}
 \sum_{q\ge1}(m\|h_u\|_{R_0,\theta_u^0})^q\\
 &\le \frac Cr\sum_u e^{-c' d_*(x,\theta_u^0)^{\beta_0}}\,
                 m\|h_u\|_{R_0,\theta_u^0}.
\end{align*}
Angles within $D_*/3$ of $E$ contribute $O(m^{-\infty})$. The others have $O(r)$ points per scaled unit arc by the count above, so the result is $O(c_3)+O(m^{-\infty})$. Choose $c_3$ small after $c_0$. This strictly improves both estimates and closes the continuity argument. The bounds are independent of $N$. For $R<R_0$ the tail in degrees above $N$ is at most $(R/R_0)^{N+1}$ times the bound at $R_0$, uniformly in time. The limiting absolute norms at $R_0$ satisfy the same bounds by monotone convergence of coefficient sums. Substitution in the integral equation gives the claimed analytic flow.
\end{proof}

At radius $R_1$ abbreviate $F_{R_1}(x_j^*)=F_j$. The preceding estimates give
\begin{equation}\label{eq:Fmass}
 \max_j F_j\ll\sqrt L,\qquad
 \sum_j F_j\ll s\sqrt L,\qquad \sum_j F_j^2\ll sL.
\end{equation}
The first bound also holds at every spatial point. On the polydisk $|w_i|\le R_1$, integrate \eqref{eq:gridmove}, multiplying it by $\ii\sg(j)\sqrt{|j|}$ for nonzero $j$. The sum on $E$ is $O(m^{-\infty})$ since $A_j^*=O(m)$ there and \eqref{eq:FS} is negligible. Consequently, with $T_K(\theta)$ denoting evaluation at those angles,
\begin{align}
 T_K(\Phi_w)-T_K(\theta^0)&=\mathcal Vw+\varepsilon(w),\notag\\
 \phi(\Phi_w)-\phi(\theta^0)&=\sqrt{A_0/M}\sum_{i\in S}w_i+O(m^{-\infty}),\qquad
 \|\varepsilon(w)\|=O(m^{-\infty}).\label{eq:movement}
\end{align}
The phase here uses a local lift. These estimates are for complex $w$ as well as real $w$.

\subsection{Derivatives of the partition}
The partition need only be smooth. Denote by $\mathcal T$ the Taylor polynomial at $w=0$ retaining the rectangular set $\nu_i\le k_1$ for every $i\in S$. We claim
\begin{equation}\label{eq:rect}
 \|\mathcal T(\Psi_E\circ\Phi_w)\|_{R_1}\le \exp(Cb_*s).
\end{equation}
The coefficients vanish outside the support of $\Psi_E$. At a fixed site $x=x_j^*$ put $f_j=A_j^*(1)-A_j^*(0)$. It has zero constant term and $\|f_j\|_{R_0,x}\le c_0$. The calculation here takes place in the quotient by the ideal $(w_i^{k_1+1}:i\in S)$. The Taylor map for smooth functions of real $w$ is multiplicative into this quotient, by Leibniz's rule. For $\varphi_j=\varphi$ or $1-\varphi$, the chain rule gives the exact finite identity
\[
 \mathcal T\big(\varphi_j(A_j^*(0)+f_j)\big)=
 \sum_{q=0}^{s k_1}\frac{\varphi_j^{(q)}(A_j^*(0))}{q!}\,\mathcal T(f_j^q).
\]
In particular, no holomorphic extension of the cutoff is assumed.

For $q\ge1$ expand $f_j^q$ as a sum over ordered $q$-tuples of nonconstant monomials. Discard tuples outside the rectangle. In each factor mark the least input index present in that monomial. This is a deterministic choice, so no multiplicity is introduced. Write $i_a$ for the mark of the $a$th factor. Each input index occurs among the marks at most $k_1$ times. The norm weight of the factor dominates $H_{x\vartheta_{i_a}}^{-1}$. Thus
\begin{align}
 \|\mathcal T(f_j^q)\|_{R_1}
 &\le (R_1/R_0)^q\|f_j\|_{R_0,x}^q
 \sup_{\text{retained tuples}}\prod_{a=1}^q H_{x\vartheta_{i_a}},
 \notag\\
 \prod_{a=1}^q H_{x\vartheta_{i_a}}
 &\le\exp\left\{-c(d_*(x,S)/b_*)^{\beta_0}
            -cq\left(\frac q{b_* k_1}\right)^{\beta_0}+Cq\right\}.
 \label{eq:markdecay}
\end{align}
If no tuple is retained the norm is zero and we set the supremum to zero. For the first inequality use total degree at least $q$ and bound the remaining sum by the unrestricted product of weighted norms. For the second, each mark has distance at least $d_*(x,S)$. Also a ball of scaled radius $v$ contains at most $C_4(1+v)$ input sites. If $q\ge 4C_4 k_1$, take $v=q/(4C_4 k_1)$. At least half the marks have distance at least $v$. Allocate half the decay to each bound. For smaller $q$ the term $Cq$ suffices.

The derivative of the scalar cutoff divided by $q!$ costs at most $C^{q+1}(q!)^{1/10}$. By the second line of \eqref{eq:markdecay} this factorial costs at most $(C(b_* k_1)^{1/10})^q$ after using the second decay term, since $t^{1/10}e^{-ct^{\beta_0}}$ is bounded. The change in radius gives at least $(R_1/R_0)^q$ in savings. Hence the norm of the nonconstant part at this site is bounded by
\[
 C e^{-c(d_*(x,S)/b_*)^{\beta_0}}\sum_{q\ge1}
    \big(C(b_* k_1)^{1/10}R_1/R_0\big)^q .
\]
The ratio is $O(b_*^{8/5}L^{-1/10})=o(1)$, uniformly even when $s=M$. The constant term has modulus at most one. Multiplication modulo the rectangular truncation does not increase the product of the absolute norms, and the sum of these spatial exponentials is $O(b_*s)$ by summing over input sites. This proves \eqref{eq:rect}, also for $s=0$.

\section{The Jacobian and the derivative estimate}\label{sec:jac}

\subsection{Change of Haar density}
Let $\mathfrak J_w$ be the Haar density ratio times the ordinary Jacobian for $\Phi_w$. For distinct starting angles its logarithmic derivative along the flow is the divergence of the velocity relative to Haar measure. Split it as $F+W$, where $F$ holds the coefficients of $g$ fixed. Write $p_j=\sum_s e^{\ii j\theta_s(t)}$. Lemma~\ref{lem:field} in the convention of \eqref{eq:fieldflow} gives
\begin{equation}\label{eq:JacF}
 F=-\ii\sum_{a\ne0}\sg(a)g_a\left(p_{-a}+
       \frac1n\sum_{\substack{h+j=-a\\hj>0}}p_h p_j\right),
 \qquad W=\frac1n\sum_s(\partial_{\theta_s}^{\rm coeff}g)(\theta_s).
\end{equation}
Only coefficients are differentiated in $W$. The expression for $F$ removes all collision denominators. Exponentiating the integrated formula extends $\mathfrak J_w$ analytically to our polydisk. Indeed the identity holds near zero for real $w$, and its right hand side is analytic there and throughout the polydisk by Lemma~\ref{lem:flow}.

Write $Z_j=|P_j^+(0)|$. For $|w_i|\le R_1$ we have $|P_j^\pm(t)|\le Z_j+C\sqrt L$. The initial negative part is the conjugate of the positive. For the change use the derivative bound in \eqref{eq:kernels}, displacements $O(\sqrt L/n)$, and $O(r)$ angles per unit arc outside the $D_*/3$ neighborhood of $E$. Inside that neighborhood the displacements are negligible. In detail the sum outside is bounded by $C(m/n)\sqrt L\sum_s(1+d_*(x_j^*,\theta_s^0))^{-2}\ll\sqrt L$.

The expression for $F$ equals the grid average of
\[
 \ii g(x_j^*)\left[
 m(P_j^+-P_j^-)+\frac{m^2}{n}\big((P_j^+)^2-(P_j^-)^2\big)\right].
\]
This uses $\deg g\le2K$, the support and plateau of $D_c$, and the grid size $J_*>14K$. Thus \eqref{eq:Fmass} gives
\begin{equation}\label{eq:boundF}
 |F|\le CsL+C\sum_j F_j(Z_j+Z_j^2/r).
\end{equation}

For $W$ let $\mathsf P_z=(P_K(z-x_j^*)/J_*)_j$, let $\mathsf P$ have these rows at the grid sites, and set $\mathsf A=\operatorname{diag}(\mathbf1_{j\notin E} A_j^*)$. Define
\[
 \mathsf B_z=\mathsf P_z-\mathsf P_z\mathsf A(I+\mathsf P\mathsf A)^{-1}\mathsf P .
\]
Differentiate \eqref{eq:fieldflow} with respect to a current angle $\theta_u$, keeping $z$ fixed. On the grid the derivative of the solution vector is
$-(I+\mathsf P\mathsf A)^{-1}\mathsf P(\partial_{\theta_u}\mathsf A)g|_{\rm grid}$. Substituting it back and using $\partial_{\theta_u}A_j^*=-D_K'(x_j^*-\theta_u)/n$ gives
\begin{equation}\label{eq:coeffder}
 (\partial_{\theta_u}^{\rm coeff}g)(z)=\frac1n
 \sum_{j\notin E}(\mathsf B_z)_j D_K'(x_j^*-\theta_u)g(x_j^*).
\end{equation}
In particular the sign is positive. With $z=\theta_u(t)$ the entries of $\mathsf B_z$ are bounded by $C e^{-c d_*(\theta_u^0,x_j^*)^{\beta_0}}$. Indeed the exponential row weight imposed after \eqref{eq:fieldflow} is submultiplicative along each path in the Neumann series, and the first row has bounded weighted sum by \eqref{eq:kernels} and \eqref{eq:boot}. Consequently
\[
 |W|\ll\frac{m^2}{n^2}\sum_{u,j}
     e^{-c d_*(\theta_u^0,x_j^*)^{\beta_0}} F_j
 \ll \frac1r\sum_j F_j + O(m^{-\infty})\ll 1+sL .
\]
For angles farther than $D_*/3$ from $E$ use the $O(r)$ count on unit arcs meeting that set. For closer angles either $d_*(\theta_u^0,x_j^*)>D_*/3$ or $x_j^*$ is within $2D_*/3$ of $E$ and $F_j=O(m^{-\infty})$. We obtain
\begin{equation}\label{eq:Jacbd}
 \log|\mathfrak J_w|\le C(1+sL)+C\sum_j F_j(Z_j+Z_j^2/r).
\end{equation}

\subsection{Translating the test exactly}
\begin{proof}[Proof of Proposition~\ref{pr:mixed}]
First take real $w$ supported on $S$ near zero. At fixed $m$ extend the angular velocity smoothly on the torus, multiplying by a cutoff equal to one on a neighborhood of $\operatorname{supp}\Psi_E$ and supported in the open set where $|A_j^*|<3c_0$ off $E$. This is possible by the support margins. Its time-one map is a diffeomorphism, agreeing with the local flow at small $w$ for initial points in the support, by compactness. In $J_{f,E}(v+w)$ change variables by this map and $G\mapsto G+\Delta_w$, where globally
\[
 \Delta_w=\tau^{-1}\left(\mathcal Vw-
 \sigma(T_K(\Phi_w)-T_K(\theta^0))\right).
\]
This change has triangular Jacobian. Now $y$ changes exactly to $y+\mathcal Vw$ everywhere, so the test is $f(y-\mathcal Vv)$, independent of $w$. On the support, its accompanying translation has the local analytic formula
\[
 \Delta_w=\frac{1-\sigma}{\tau}\mathcal Vw-
                \frac{\sigma}{\tau}\varepsilon(w).
\]
Fractions act on real pairs. The second term is $O(m^{-\infty})$ by \eqref{eq:movement} and $\tau_j\ge m^{-25}$.

Differentiate the real change of variables against angular Lebesgue measure first, including the transformed Haar density in the integrand. For each fixed dimension and derivative order, compactness of the angle torus and a Gaussian bound times a polynomial in $|G|$ justify differentiation under the integral. All jets of the partition vanish outside its support. On the full measure set of distinct starting angles divide by the initial Haar density and use \eqref{eq:JacF}. This procedure avoids any domination assumption on quotients at collisions.

Relative to the unweighted measure on $U,G$, the transformed integrand apart from $f$ and the smooth partition is the analytic function
\begin{align*}
 \mathcal A(w)={}&\mathfrak J_w\,w_A(\phi(\Phi_w))
       \exp(-G\cdot\Delta_w-\Delta_w\cdot\Delta_w/2)\\
 &{}\times\exp\left(y\cdot\mathcal Vv-
  \frac{|\mathcal Vv|^2+|v|^2}{2}
       +y\cdot\mathcal Vw-v\cdot w+
       \frac{(\mathcal Vw)\cdot(\mathcal Vw)-w\cdot w}{2}\right).
\end{align*}
The cancellation of the mixed $\mathcal Vv,\mathcal Vw$ terms is useful for uniformity in $v$.

On the polydisk, the new phase factor is at most $C A_0^{-1/2}e^{C(1+sR_1^2)}$ by \eqref{eq:movement}, \eqref{eq:subgauss} and $s\le M$. The noise translation has norm $O(1+\sqrt s R_1)$ since $(1-\sigma)/\tau\le1$. Use $|v\cdot w|\le |v|^2/8+CsR_1^2$. The two additional linear terms involving $y,G$ are bounded in absolute value by
\begin{equation}\label{eq:lins}
 R_1\sum_{i\in S}\left(|(\mathcal V^\top y)_i|+
 \left|\left(\mathcal V^\top\frac{1-\sigma}{\tau}G\right)_i\right|\right)
       +m^{-10}|G|.
\end{equation}
This is a bound for the supremum over the entire polydisk. Both projected vectors satisfy \eqref{eq:gridgauss} by their operator norms and \eqref{eq:subgauss}.

\smallskip
\noindent\textit{Integrating the supremum.}
If a real vector $Z$ satisfies \eqref{eq:gridgauss}, then for nonnegative $t_j$ of sufficiently small maximum,
\begin{equation}\label{eq:subquad}
 \E_0\exp\left(\sum_j t_j Z_j^2\right)\le\exp\left(C'\sum_j t_j\right).
\end{equation}
Introduce independent real standard normals $g_j$ and exponentiate the linear form with coefficients $\sqrt{2t_j}g_j$. Integrate in $Z$ first and use the Gaussian square moment formula. This also bounds sums of squares in disjoint real pairs. In \eqref{eq:Jacbd} use
$F_j Z_j\le C_\epsilon\sqrt L F_j+\epsilon F_j Z_j^2/\sqrt L$.
By \eqref{eq:Fmass} and $\sqrt L/r\to0$, the quadratic coefficients have arbitrarily small maximum for small fixed $\epsilon$ and large $m$, and sum $O(s)$. Thus for each fixed positive power the exponential of the majorant in \eqref{eq:Jacbd} has expectation $\le e^{C(1+sL)}$, restricting to the support where necessary. The same is true for \eqref{eq:lins} by completing squares and using \eqref{eq:subquad}, with the last term bounded using $m^{-10}|G|\le 1+m^{-20}|G|^2$.

For the Jacobian, \eqref{eq:subquad} is applied to the real and imaginary components of $P_j^+(0)$, since $Z_j^2$ is the sum of their squares. No centered subgaussian bound for the moduli is required. For the two projected vectors one may apply Cauchy--Schwarz to separate their exponential moments.

Apply H\"older to the supremum of $|\mathcal A|$ on the support with exponent $5/4$ for $\exp(y\cdot\mathcal Vv)$ and exponents $15,15,15$ for the Jacobian majorant, the exponential of \eqref{eq:lins} and the support event, respectively. The first costs $e^{5|\mathcal Vv|^2/8}$ by \eqref{eq:subgauss}. The net exponent in $v$ is at most $|\mathcal Vv|^2/8-3|v|^2/8\le-|v|^2/4$. The support event costs $O(\exp(-cr^2|E|))$ by \eqref{eq:gridgauss}. As $R_1^2\le L$ this proves
\[
 \E_0\left[\mathbf1_{\operatorname{supp}\Psi_E}
     \sup_{|w_i|\le R_1}|\mathcal A(w)|\right]
 \le C A_0^{-1/2}\exp(CsL-cr^2|E|-|v|^2/4).
\]
Finally, write $p_\rho$ for the coefficients of $\mathcal T(\Psi_E\circ\Phi_w)$. For every permitted $\alpha$, Cauchy's formula in the translation variables gives
\[
 \left|\sum_{\rho\le\alpha}p_\rho [w^{\alpha-\rho}]\mathcal A(w)\right|
 \le R_1^{-|\alpha|}\sup_{|w_i|\le R_1}|\mathcal A(w)|
       \sum_\rho |p_\rho| R_1^{|\rho|}.
\]
The left side is the modulus of the normalized real derivative at zero of the product. The sum on the right is at most $\exp(Cb_*s)$ by \eqref{eq:rect}, with no factor for the number of subindices. Use $|f|\le1$ and integrate. This proves \eqref{eq:mixedstrong}, including $s=0$, and thus \eqref{eq:mixed} and \eqref{eq:remove}.
\end{proof}

\section{From the enlarged law to the exact profile}\label{sec:conclusion}

We keep the coefficient $B_\sigma$ in the exponent until projection. Replacing it by $B$ using only $B_\sigma/B\to1$ would be insufficient for a high order expansion when $B\to0$.

\subsection{Two independent extensions of the data}
Under the Gaussian reference let $X$ use the sharp first $m$ coordinates. Form two copies $X_1,X_2$ of $X_\sigma$ by using the same first $m$ coordinates and filling the remaining $K-m$ positions independently in each copy. Let $B'=\max(B_\sigma,B)$, and let $Z,Z_1,Z_2$ be independent standard complex Gaussians.

\begin{lemma}\label{lem:copies}
Every fixed mixed moment of $(X,X_1,X_2)$ and their conjugates differs by at most $m^{-1/3+o(1)}$ from the corresponding moment of
\begin{equation}\label{eq:copygauss}
 (W,W+W_1,W+W_2),\qquad
 W=\sqrt B\,Z,\quad W_i=\sqrt{B'-B}\,Z_i .
\end{equation}
\end{lemma}
\begin{proof}
Assign the two signs to conjugate and unconjugated factors, respectively. The rotations of all Gaussian coordinates jointly give zero for unequal sign counts. In a balanced moment, move the two signs to the circles of Section~\ref{sec:gas}. The one-point normalizations cancel the Gaussian self-contractions. A pair belonging to lists $u,v\in\{0,1,2\}$, where $0$ denotes $X$, has factor
\[
 b_{uv}(z/z')^{-\epsilon\epsilon'},\qquad
 b_{uv}(t)=\exp\left(\sum_{j\le K} c_j^{uv}(t^j+t^{-j})/j\right).
\]
Here $c_j^{uv}$ is the product of the two tapers at $j$ if that input is shared, zero otherwise. The sharp taper is $\mathbf1_{j\le m}$. For a pair from the same extended list $c_j^{uu}=\sigma_j^2$. For distinct lists it is $c_*$ or $c_*^2$ up to $m$ and zero above. All these functions satisfy the estimates used in \eqref{eq:Umean}, including the far-pair replacement by $C$ or its reciprocal. The assignment of values to the individual pairs does not affect that replacement.

For $p$ positive and $p$ negative signs the powers cost $e^{-2par}=m^{-p+o(1)}$. Apply \eqref{eq:dom} and its matching regions as in Section~\ref{sec:pairings}. With error $O(m^{-1/3+o(1)})$ the integral is the sum over matchings of products of $[t^n]b_{uv}(t)$. These coefficients equal $B$ for the sharp list, $B_\sigma$ for the same extended list, and $B+O(m^{-47})$ for distinct lists by coefficient positivity as after \eqref{eq:tapered}. Also $B'-B_\sigma=O(m^{-47})$. Since all coefficients are $m^{o(1)}$, this is exactly the Gaussian pairing formula for \eqref{eq:copygauss} to the stated precision.
\end{proof}

\subsection{The bounded window}
Let $L_\mu=\dd\mu/\dd\gamma_K$, which exists by the added Gaussian noise. From \eqref{eq:remove} and \eqref{eq:Iasymp}, for some fixed $c>0$,
\begin{equation}\label{eq:likgood}
 \left|L_\mu-e^{2\Re X_\sigma-B_\sigma}\right|
 \le C m^{-c}\left(1+ e^{2\Re X_\sigma-B_\sigma}\right)
 \quad\text{outside probability }O(m^{-c})\text{ under }\gamma_K.
\end{equation}
Here we used Markov's inequality for $|L_\mu-I|$. This bound is useful on sets where the exponential is bounded. We control the contribution of the exceptional sets by normalization below.

Assume $B\to\lambda<\infty$ in \eqref{eq:scale}. By Lemma~\ref{lem:copies}, $\E|X_\sigma-X|^2=o(1)$, and $X$ converges in law to $\sqrt\lambda Z$ by Theorem~\ref{th:quant}. It follows that
\[
 (X,L_\mu)\ \Longrightarrow\
   (\sqrt\lambda\,Z,e^{2\sqrt\lambda\,\Re Z-\lambda}).
\]
The limiting likelihood has mean one. Since $L_\mu\ge0$ and $\E L_\mu=1$, the likelihoods are uniformly integrable along the sequence. Indeed $\E(L_\mu-H_0)_+=1-\E(L_\mu\wedge H_0)$ converges for fixed $H_0$ to the corresponding mean excess of the limiting likelihood, which vanishes as $H_0\to\infty$. Use $u\mathbf1_{u>2H_0}\le 2(u-H_0)_+$ for $u\ge0$. For each fixed $H_0$ the difference between $L_\mu\wedge H_0$ and $e^{2\Re X-B}\wedge H_0$ tends to zero in mean by the joint convergence and boundedness. Consequently
\begin{equation}\label{eq:liftclip}
 \lim_{H_0\to\infty}\limsup_n
 \E_{\gamma_K}\left|L_\mu-\min(H_0,e^{2\Re X-B})\right|=0 .
\end{equation}
The same conclusion holds for $B=O(1)$ by taking convergent subsequences, since the error in replacing the truncated likelihood is bounded by its excess above $H_0$ plus a bounded difference tending to zero, and the limiting lognormal second moments are uniformly bounded for bounded $\lambda$.

For $n>2m$ the law $\mu_0$ is absolutely continuous. At angles with distinct eigenvalues the map to the traces and phase has surjective real derivative, since a trigonometric polynomial of degree at most $m$ vanishing at those $n$ points is zero. The joint law therefore has a density by local submersion coordinates. Rotation back by the phase gives absolute continuity of $\mu_0$ using \eqref{eq:tv}. Conditional expectation of $L_\mu$ onto the first $m$ Gaussian coordinates gives the projected likelihood and contracts $L^1$. Thus \eqref{eq:liftclip} and Corollary~\ref{cor:smooth} give \eqref{eq:clipL} at zero angle. Rotation gives it uniformly in $\phi$.

\subsection{All fixed orders at the lower edge}
Suppose now $B\to0$ in \eqref{eq:scale}. For fixed integer $h_0\ge0$ put
\[
 Q_{h_0}(x,b)=
 \sum_{j+2k\le h_0}\frac{(2\Re x)^j(-b)^k}{j!\,k!}
 \qquad (j,k\ge0).
\]
These are the Taylor truncations in the scalar $t$ of $\exp(2t\Re x-t^2b)$, evaluated at $t=1$. We claim
\begin{equation}\label{eq:largeexp}
 \|L_\mu-Q_{h_0}(X_\sigma,B_\sigma)\|_{L^1(\gamma_K)}
      =O_{h_0}(B^{(h_0+1)/2}).
\end{equation}
Indeed all fixed absolute moments of $X_\sigma/\sqrt B$ are bounded by Lemma~\ref{lem:copies}, since $B_\sigma\sim B$ and $B^{\pm1}=m^{o(1)}$. On the good set in \eqref{eq:likgood} intersected with $|X_\sigma|\le1$, the integrated Taylor remainder is $O_{h_0}(B^{(h_0+1)/2})$, by bounding it pointwise by $C_{h_0}(|X_\sigma|+\sqrt{B_\sigma})^{h_0+1}$. The integral of the absolute polynomial on the complement is of this order by high fixed moments and Cauchy--Schwarz. Finally
\[
 \E Q_{h_0}(X_\sigma,B_\sigma)=1+O(m^{-1/3+o(1)})
\]
by comparison with $\sqrt{B'}Z$, since the Gaussian expectation at parameter $B'$ is identically one coefficientwise. The signed integral of $L_\mu$ minus the polynomial is therefore negligible. Its negative part on the complement is bounded by the absolute polynomial because $L_\mu\ge0$. This proves \eqref{eq:largeexp} without estimating a positive likelihood tail directly.

Let $\mathcal F_m$ be the first $m$ Gaussian coordinates. We have
\[
 \left\|\E[Q_{h_0}(X_1,B_\sigma)\mid\mathcal F_m]
                   -Q_{h_0}(X,B)\right\|_2^2=O(m^{-1/3+o(1)}).
\]
In fact the left side is the expectation of the product of the two differences $Q_{h_0}(X_i,B_\sigma)-Q_{h_0}(X,B)$, by conditional independence. Replace the triple by \eqref{eq:copygauss} and $B_\sigma$ by $B'$ using Lemma~\ref{lem:copies}. The resulting expectation is zero, since conditionally on $W$
\[
 \E[e^{2t\Re(W+W_i)-t^2 B'}\mid W]=e^{2t\Re W-t^2B}
\]
coefficientwise. This is the reason for keeping the tapered variance through projection. Now project \eqref{eq:largeexp} and apply Corollary~\ref{cor:smooth}. The two polynomially small errors are $o(B^A)$ for every fixed $A>0$. Replacing $Q_{h_0}(X,B)$ by $e^{-B}\sum_{j=0}^{h_0}(2\Re X)^j/j!$ costs $O_{h_0}(B^{(h_0+1)/2})$ in $L^1$ by the same moment bounds. Rotation gives \eqref{eq:edgeexp}.

Write $\mathcal L_U=\int\mathcal L_\phi\,\dd\phi/(2\pi)$. Taking the first and second orders in the polynomial expansions gives in $L^1$
\[
 \mathcal L_0-1=2\Re X+O_{L^1}(B),\qquad
 \mathcal L_U-1=|X|^2-B+O_{L^1}(B^{3/2}).
\]
By convergence of $X/\sqrt B$ to $Z$ under the reference and its bounded fourth moments, the constants are $\E|\Re Z|=1/\sqrt\pi$ and $\tfrac12\E||Z|^2-1|=1/e$. The triangle inequality gives $|d_D-d_S|\le d_U$. This proves Theorem~\ref{th:lik}.

\subsection{All four distances}
\begin{proof}[Proof of Theorem~\ref{th:profile}]
For $B\to\lambda\in(0,\infty)$ we are in \eqref{eq:scale} by Lemma~\ref{lem:tuning}. The two likelihoods $\mathcal L_0,\mathcal L_U$ are approximated in $L^1$ by the truncation in \eqref{eq:clipL} at zero angle and its rotation average, with the limits taken in order. At fixed truncation these are bounded continuous functions of $X$ and $B$. Use $X\Rightarrow\sqrt\lambda Z$ under $\gamma_m$ and then remove the truncation in the limit by monotone convergence for each nonnegative likelihood and hence by $L^1$ convergence. The limiting likelihoods relative to $\gamma_1$ are $l_\lambda$ and $\bar l_\lambda$. Their three pairwise distances with the constant one are \eqref{eq:profile}. For $l_\lambda$ the region $l_\lambda>1$ is $\Re z>\sqrt\lambda/2$ and the two real normals have variance $1/2$, giving the displayed formula for $F_S$.

At zero the limits vanish by continuity. At infinity the three limiting laws are pairwise separated asymptotically. Under the two shifted models the modulus divided by $\sqrt\lambda$ tends to one, and under the unshifted model it tends to zero. A disk about $\sqrt\lambda$ of radius $\lambda^{1/4}$ has probability tending to one under the fixed shift and zero under a uniform rotation of that shift. Projection onto fewer traces can only reduce each distance, so comparison with fixed finite offsets and Lemma~\ref{lem:tuning} give both endpoint assertions for arbitrary lists. For offsets converging to a fixed finite $t$ the same lemma gives $B\to e^t$. Compact uniformity follows by subsequences and continuity of the limiting functions, which follows from continuity in $L^1$ of the Gaussian shift densities.
\end{proof}

\subsection{How much of the determinant can be recovered?}
For $j=0,1$ define $I_j(v)=\int_0^{2\pi}\cos(jt)e^{v\cos t}\,\dd t/(2\pi)$. Put $a(x)=x I_1(2|x|)/(|x| I_0(2|x|))$ for $x\ne0$ and $a(0)=0$.
\begin{corollary}\label{cor:risk}
For $B\to\lambda\in(0,\infty)$ the estimator $a(X(T_m(U)))$ attains, up to $o(1)$, the infimum of $\E|\widehat D-D|^2$ over all measurable complex estimates from the observed traces. The limiting infimum is
\[
 1-\E\left[\left(\frac{I_1(2\sqrt\lambda\,|Z+\sqrt\lambda|)}
                         {I_0(2\sqrt\lambda\,|Z+\sqrt\lambda|)}\right)^2\right].
\]
The endpoint risks are one at zero and zero at infinity.
\end{corollary}
\begin{proof}
Project any decision to the closed unit disk. The loss is then at most four. Apply \eqref{eq:clipL} jointly with uniform $\phi$, so the risks, including the infimum, are approximated uniformly over decisions by those for the truncated weights. For fixed truncation the infimum is obtained by taking the angular mean of $e^{\ii\phi}$ with these weights normalized at each $X$. The corresponding integrated loss is a bounded continuous function of $X,B$, as is the loss for $a(X)$ integrated with the same weights. Pass to the Gaussian limit and remove the truncation in $L^1$. In the limiting model $X=\sqrt\lambda Z+\lambda e^{\ii\phi}$ the conditional angular density is proportional to $\exp(2\Re(e^{-\ii\phi}X))$. Its mean is $a(X)$. The risk is $1-\E|a(X)|^2$, giving the formula by rotation. At zero use \eqref{eq:tv} and bounded loss. At infinity use the moment estimate on a prefix with arbitrarily large fixed limiting $B$, then let that limit grow.
\end{proof}

\clearpage
\section*{Verification and methodology}

\noindent\textit{Finite checks.}
The companion script \textit{anc/check.py} uses integer and rational arithmetic. It compares the divergence and the observed rows in Lemma~\ref{lem:field} with direct polynomial expansion on 8,190 inputs. It also verifies 575 mixed Schur specializations in Lemma~\ref{lem:transfer} by multiplying alternants, 1,600 instances of the paired estimates used in \eqref{eq:balance}, and 210 instances of the determinant reduction following \eqref{eq:twoD}. The second script \textit{anc/likelihood\_checks.py} compares the two sides of \eqref{eq:fred} as power series through order six in 140 tests, including both winding directions by reflection. It checks 2,175 groups of connected graphs in the tree identity, 96 rational matrices for the corrected positive kernel after \eqref{eq:variancepenalty}, and 1,092 Gaussian projection identities through degree twelve. The script \textit{anc/flow\_checks.py} uses dual numbers over the rationals to differentiate the finite system directly, testing 48 rows of \eqref{eq:gridmove}, 96 derivatives in \eqref{eq:coeffder} and 12 complete divergences in \eqref{eq:JacF}. It uses complexified inputs, with either no site omitted or the site at angle zero omitted. These finite algebraic checks cannot certify the uniform estimates in Lemma~\ref{lem:flow} or Proposition~\ref{pr:mixed}.

\smallskip
\noindent\textit{Numerical evaluation.}
Figure~\ref{fig:profiles} and the center values are numerical evaluations of \eqref{eq:profile}. For $F_U$ integrate the positive part of $1-\bar l_\lambda$ up to the unique crossing radius. For $F_D$ condition on radius $r_0$, write $u=2\sqrt\lambda r_0$, and integrate the positive angular difference where $\cos\theta>\log I_0(u)/u$. The script \textit{anc/profile.py} also integrates the opposite differences as a check at integer offsets. Run the checks with Python 3.10 or later and assertions enabled. Only the figure script requires NumPy and SciPy. None of the proofs depends on numerical evidence.

\smallskip
\noindent\textit{Use of AI.}
This paper was developed with OpenAI ChatGPT and Codex (GPT-6) throughout, including problem selection, proof construction, literature searches, computation, writing and revision. It incorporates earlier unpublished calculations on determinant prediction, polynomial integration by parts and the Hellinger affinity of special unitary traces. In particular the two-circle inversion and the localization argument develop the approach of the earlier affinity draft. All arguments needed from those calculations are included above. The proofs have not been formally verified.

\medskip
\noindent\small Anthony Andiles \quad
\href{https://orcid.org/0009-0006-5700-0935}{ORCID 0009-0006-5700-0935}

\end{document}